\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Prb}{\mathbb P}
\newcommand{\calH}{\mathcal H}
\newcommand{\calL}{\mathcal L}
\newcommand{\av}{\mathop{\mathrm{av}}}
\DeclareMathOperator{\TV}{TV}

\numberwithin{equation}{section}
\newcommand{\qmodule}[1]{\href{https://github.com/Renriviera/quadratic-moats-lean/blob/0dee9f4b5e2ba6764bc5e8e4d6892691f9c6f485/QuadraticMoat/#1.lean}{\texttt{#1}}}
\newcommand{\gmodule}[1]{\href{https://github.com/Renriviera/quadratic-moats-lean/blob/0dee9f4b5e2ba6764bc5e8e4d6892691f9c6f485/OAI/NumberTheory/GaussianMoat/#1.lean}{\texttt{#1}}}
\hypersetup{pdftitle={Bounded-Step Walks on Irreducibles in Quadratic Number Fields},pdfauthor={Romain Popescu}}
\title{Bounded-Step Walks on Irreducibles\\in Quadratic Number Fields}
\author{Romain Popescu\thanks{GPT Astra assisted with the preparation and editing of this exposition.}}
\date{November 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $K$ be a quadratic number field and fix a real number $D$.
In the full Minkowski embedding of its ring of integers, join two
distinct irreducible elements when their distance is at most $D$.
We prove that the cardinalities of the connected components have a
common finite bound depending only on $K$ and $D$. Associates are
counted individually. The proof extends the entropy argument for
Gaussian primes by sieving with conjugate pairs of principal prime
ideals. The sieve can remove infinitely many irreducibles in a real
quadratic field. We show that, for each fixed radius, only finitely
many of these exceptional elements lie within that radius of one
another. This permits their restoration and proves the bound for the
entire graph.
\end{abstract}

\section{The quadratic statement and the finite sieve}
\label{sec:introduction}\label{sec:intro}
The Gaussian moat problem asks whether one can walk to infinity through
distinct Gaussian primes with a fixed upper bound on the length of each
step. A large prime-free disk does not settle the question: a path in
the plane may go around it. The proof in~\cite{GaussianSource} instead
constructs a finite periodic sieve that obstructs every such path.
We show that the same mechanism applies to the irreducibles in the ring
of integers of every quadratic field, including real fields and rings
without unique factorization.

\subsection{The statement and the metric}
Fix a quadratic number field $K$, its ring of integers $\mathcal O_K$,
discriminant $\Delta_K$, and ordinary ideal class number $h_K$.
Write $n(\alpha)=N_{K/\mathbb Q}(\alpha)$ for the signed field norm
and $N(\alpha)=|n(\alpha)|$ for its absolute value. Algebraic conjugation
is denoted by a bar; in a real quadratic field it is not ambient complex
conjugation. Use the additive embedding
\[
 \Phi(\alpha)=
 \begin{cases}
  \sigma(\alpha)\in\mathbb C\cong\mathbb R^2,&K\text{ imaginary},\\
  (\sigma_1(\alpha),\sigma_2(\alpha))/\sqrt2\in\mathbb R^2,
      &K\text{ real},
 \end{cases}
 \qquad |\alpha|:=\|\Phi(\alpha)\|_2.
\]
The image $\Lambda=\Phi(\mathcal O_K)$ is a full planar lattice of covolume
$c_K=\sqrt{|\Delta_K|}/2\ge\sqrt3/2$. These normalizations have
\begin{equation}\label{eq:quadratic-control}
 0<N(\alpha)\le |\alpha|^2\quad(\alpha\ne0).
\end{equation}
For an imaginary field this is equality. For a real field it is
$|xy|\le(x^2+y^2)/2$. Every nonzero lattice vector therefore has
length at least $1$. Ring multiplication will always be distinguished
from operations on the ambient Euclidean plane. The underlying facts
about norms, discriminants, and lattices are standard; see
\cite[Sections 2 and 4]{MilneANT}.

Let $G_{K,D}$ have all irreducible elements of $\mathcal O_K$ as vertices,
with an edge between distinct $\alpha,\beta$ when $|\alpha-\beta|\le D$.
Here irreducible means a nonzero nonunit with no factorization into two
nonunits; it is not assumed to be a prime element.

\begin{theorem}[Uniform quadratic component bound]\label{thm:main}\label{cor:uniform}
For every quadratic number field $K$ and every real $D$, there is
$B_{K,D}\in\N$ such that every component of $G_{K,D}$ has at most
$B_{K,D}$ vertices. In particular, there is no infinite injective
bounded-step walk on irreducibles in the full Minkowski embedding.
\end{theorem}

The theorem also holds for any other fixed Euclidean normalization of
the full Minkowski embedding, or for Euclidean integral-basis coordinates:
the two norms are related by a fixed invertible real linear map, so a
step bound in one implies a fixed step bound in the other. It makes no
claim about projection to only one real embedding.
In particular, the usual unscaled real embedding
$(\sigma_1,\sigma_2)$ has distances $\sqrt2$ times those used here.
Thus its graph with step bound $D$ is our graph with step bound
$D/\sqrt2$. Distinct associates are distinct vertices throughout.

The proof has two parts. First we choose finitely many principal primes
whose multiples meet every infinite simple bounded-step walk in the
ambient lattice. Periodicity then bounds the size of each component
that survives the sieve. Second we put back the irreducibles removed
by the sieve. The difficulty in this step occurs already in
$K=\mathbb Q(\sqrt 2)$: multiplication by powers of $1+\sqrt 2$
produces infinitely many distinct associates of a single irreducible.
What controls their effect on components is the spacing between
distinct exceptions. Fixing their difference and their two signed
norms leaves at most two possible pairs.

\subsection{Historical context}
Gethner and Stark trace the question to Basil Gordon at the 1962
International Congress of Mathematicians in Stockholm
\cite[p.~289]{GethnerStark}. Erd\H{o}s later credited Gordon and Motzkin,
recalling that Motzkin had told him the problem at the Pasadena number
theory meeting in November 1963~\cite[p.~69]{Erdos1977}.

The early computations fixed the starting point. Jordan and Rabung
found that steps of length at most $\sqrt{10}$ cannot take a walk from
the origin to infinity; their later paper studied local configurations
of Gaussian primes~\cite{JordanRabung1970,JordanRabung1976}.
Gethner, Wagon, and Wick raised the computed step bound to
$\sqrt{26}$~\cite{GethnerWagonWick}. Tsuchimura reached $6$ by a
parallel search that bounded the distance attainable from the origin,
adjoined as an initial vertex~\cite{Tsuchimura}. These results bound
one component for specified step lengths. A different geometric
obstruction applies along a prescribed line. Gethner, Wagon, and Wick
constructed arbitrarily large prime-free disks centered on any line
through two Gaussian integers~\cite[Theorem~4.1]{GethnerWagonWick}.
Magness, Nugent, and Robertson subsequently studied divisibility and
the distribution of primes on such lines~\cite{GaussianLines}.

The requirement of uniformity over starting primes appears explicitly
in Gethner and Stark. They constructed periodic obstructions for step
bounds $\sqrt{2}$ and $2$, and proposed sieving by further small primes
for larger steps~\cite[pp.~290--292]{GethnerStark}. Vardi gave both a
percolation model for prime walks and a deterministic criterion: if the
Gaussian integers coprime to a fixed modulus admit no infinite walk of
a given step bound, periodicity gives a uniform component bound
\cite[Theorem~1.1 and Proposition~6.2]{Vardi}. An attempted general
proof by Stumpenhusen was withdrawn after an error in the moat-width
calculation~\cite{Stumpenhusen}. OpenAI constructed a finite sieve for
every step bound and thereby proved uniform boundedness for the
Gaussian-prime graph~\cite{GaussianSource}.

\paragraph{Other quadratic rings.}
Prasad used Delaunay triangulations and minimum spanning trees to search
for moats in imaginary quadratic rings with unique
factorization~\cite{Prasad}. Bandara studied finite Gaussian and
Eisenstein prime graphs and showed that the Eisenstein graph can
change only when the squared step bound crosses an integer of the form
$a^2-ab+b^2$~\cite{Bandara}.

For a real quadratic example, Li, Miller, Popescu, Sarnecki, and
Wattanawanichkul modeled primes $a+b\sqrt{2}$ in the $(a,b)$-plane
and studied walks near the asymptotes of $a^2-2b^2$. They conjectured
that no bounded-step prime walk in $\mathbb Z[\sqrt{2}]$ is
unbounded~\cite[Conjecture~22]{RealWalks}. Theorem~\ref{thm:main}
implies their conjecture. Indeed, a displacement with coefficient
vector $(u,v)$ has squared length $u^2+2v^2$ in our normalization.
A coefficient-plane step of length at most $k$ therefore has Minkowski
length at most $\sqrt{2}\,k$. All vertices reachable with such steps
belong to one finite Minkowski component.

\subsection{A finite obstruction and the route to its proof}

Let $\mathcal P_K^{\mathrm{pr}}$ be the rational primes unramified in $K$
that split into two principal prime ideals. For each of these choose
$(\pi_p)=\mathfrak p_p$, so $(\overline{\pi_p})=\overline{\mathfrak p_p}$,
$N(\pi_p)=p$, and $\pi_p\overline{\pi_p}=\pm p$.
The arithmetic and the positive-density supply are proved in
Section~\ref{sec:preliminaries}. For a finite set
$\mathcal P\subset\mathcal P_K^{\mathrm{pr}}$ put
\[
 \mathcal A(\mathcal P)=\{z\in\mathcal O_K:
          \pi_p\nmid z,\ \overline{\pi_p}\nmid z\ (p\in\mathcal P)\}.
\]
This set is periodic under $Q\mathcal O_K$, where $Q=\prod_{p\in\mathcal P}p$.

\begin{theorem}[Finite sieve obstruction]\label{thm:sieve}
For each fixed $K$ and $D\ge1$, some finite
$\mathcal P_D\subset\mathcal P_K^{\mathrm{pr}}$ has the property that
$\mathcal A(\mathcal P_D)$ contains no infinite injective $D$-step walk.
The finite selection depends only on $K,D$, not on the walk or its start.
\end{theorem}

Changing generators by units does not change the sieve. When
$K=\mathbb Q(i)$, the family $\mathcal P_K^{\mathrm{pr}}$ consists
precisely of the primes $p\equiv1\pmod4$, recovering the Gaussian setting;
see~\cite{Conrad}
for the usual classification of Gaussian primes.

\paragraph{Why unique factorization is unnecessary.}
The sieve uses generators only for the selected principal prime ideals.
If an irreducible is removed by the sieve, its quotient by the selected
prime element is a unit, so its signed norm belongs to a finite set.
In an imaginary quadratic field these exceptions form a finite set.
In a real quadratic field they can form infinitely many associates, but
only finitely many exceptional elements lie within any fixed distance
of another exception. Indeed, fixing the displacement and both norms
fixes the trace and norm of a suitable quotient, leaving at most two
possibilities. Section~\ref{sec:consequences} uses this quadratic
observation to restore all exceptions while preserving a uniform
component bound.

\paragraph{The finite-sieve argument.}
The geometric sampling and information estimates in
Sections~\ref{sec:geometry}--\ref{sec:budget} follow
\cite[Sections~4--8]{GaussianSource}.
Fix an arbitrary deterministic infinite self-avoiding lattice walk with
steps at most $D$. Randomness enters only through sampled times and
auxiliary choices of one of the two conjugate factors above a rational
prime. We must show that this walk cannot avoid every selected zero
residue class.

Section~\ref{sec:geometry} turns geometry into residue entropy.
A long segment has many distinct differences, even when the segment
lies in a thin rectangle. A torus-degree argument supplies the count.
Random choices of conjugate factors usually separate these differences:
determinant divisibility forces nearby bad choices to have collinear
witnesses, concentration controls each fixed line, and disjoint
neighborhoods in the Boolean cube combine the line estimates.
We sample a difference uniformly from the set of distinct differences,
choose a representative pair, and then choose one endpoint fairly.
The resulting residue entropy retains information from the starting
point and gains information from the segment.

High joint entropy must next be converted into coverage. We need most
residue classes to have a useful lower bound on their probability, not
merely a large entropy in aggregate. Section~\ref{sec:transfer} shows
how repeated continuations from an exact checkpoint achieve this.
If coverage failed, their displacement data would place the true residue
on a short list too often. Crucially, the same data serve every residue
coordinate, so their entropy cost is paid only once. This contradicts
the available joint entropy.

Section~\ref{sec:schedule} arranges the sampling operations at decreasing
scales. The resulting checkpoints have enough joint entropy and cheap
enough continuations for coverage to propagate backward. Every prime
batch uses the same terminal-time law. An independent uniform offset
makes that law nearly invariant under the small time shifts required
later; no stationarity of the original walk is assumed.

Finally, impose zero avoidance. A short word of successive increments
tests candidate starting residues. Norm separation prevents repeated
hits modulo one factor, and coverage makes these tests informative.
Section~\ref{sec:information} extracts at least $c/\log T$ units of
conditional information per increment from a batch of primes near $T$.
Section~\ref{sec:budget} adds these charges using nested residue vectors,
dyadic word lengths, and the common terminal-time law. The total is at
most the logarithm of the finite increment alphabet, whereas sufficiently
many logarithmic windows make the lower bound exceed that budget.
All parameters depend only on $K,D$, giving one finite obstruction for
every starting point and every walk.

\section{Periodicity and restoring exceptional associates}\label{sec:consequences}
The periodic reduction follows the Gaussian argument
\cite[Section 2]{GaussianSource} and its predecessors
\cite{GethnerStark,Vardi}. The additional issue is to restore exceptional
irreducibles when their unit orbits are infinite.

For $R\ge0$ define $K_R=|\{u\in\mathcal O_K:|u|\le R\}|$.
Thus every graph with nonnegative step bound $D$ has degree at most $K_D-1$.

\begin{lemma}[A periodic component bound]\label{lem:periodic}
Let $A\subset\mathcal O_K$ be invariant under translations by
$Q\mathcal O_K$, with $Q$ a positive integer. If its $D$-step graph
has no infinite injective walk, every component has at most $Q^2$ vertices.
\end{lemma}
\begin{proof}
Local finiteness and the rooted finitely branching tree of simple paths
show that an infinite component would contain an infinite simple ray
(K\"onig's lemma; see~\cite[Chapter 8]{Diestel}). Thus every component is finite. If two distinct
vertices $x,y$ in a component were congruent modulo $Q\mathcal O_K$,
translation by $v=y-x$ would be an automorphism of the graph. The
translated component meets the original at $y$, so they coincide.
It would contain $x+nv$ for every $n\ge0$, a contradiction. Reduction
modulo $Q\mathcal O_K$, which has $Q^2$ classes, is therefore injective
on each component.
\end{proof}

\begin{lemma}[Finite close pairs at finitely many norms]\label{lem:close-pairs}
Let $S\subset\mathbb Z\setminus\{0\}$ be finite and
$E\subseteq\{\alpha\in\mathcal O_K:n(\alpha)\in S\}$.
For every $R\ge0$, the set
\[
 F_R=\{\alpha\in E:\exists\beta\in E,\ \beta\ne\alpha,
                          \ |\alpha-\beta|\le R\}
\]
is finite. More precisely, $|F_R|\le2|S|^2(K_R-1)$.
\end{lemma}
\begin{proof}
Use ordered pairs $(\alpha,\beta)$ and fix their nonzero difference
$\gamma=\alpha-\beta$, of which there are at most $K_R-1$ choices.
Fix also $n(\alpha)=s$ and $n(\beta)=t$ in $S$.
For $x=\beta/\gamma\in K$, multiplicativity and
$n(x+1)=n(x)+\operatorname{Tr}_{K/\mathbb Q}(x)+1$ give
\[
 n(x)=\frac{t}{n(\gamma)},\qquad
 \operatorname{Tr}_{K/\mathbb Q}(x)
     =\frac{s-t-n(\gamma)}{n(\gamma)}.
\]
Consequently $x$ is a root in $K$ of the fixed polynomial
\[
 X^2-\frac{s-t-n(\gamma)}{n(\gamma)}X+
                       \frac{t}{n(\gamma)}.
\]
There are at most two such roots, hence at most two ordered pairs for
each $(\gamma,s,t)$. Every member of $F_R$ is the first coordinate of
one ordered pair, proving the bound. No theorem about unit equations
and no positivity of the signed norm is required.
\end{proof}

\begin{lemma}[Restoration with infinitely many exceptions]\label{lem:restore}
Let $D\ge0$ and let $M\ge1$ be an integer. Suppose all $D$-step components
of $A\subset\mathcal O_K$ have at most
$M$ vertices. Let $V\subseteq A\cup E$, where $A\cap E=\varnothing$,
and suppose $F_R$ as in Lemma~\ref{lem:close-pairs} is finite for
$R=(M+1)D$. Every $D$-step component of $V$ then has at most
\[
 \max\{M,\ \max\{1,|F_R|\}\,[1+(K_D-1)M]\}
\]
vertices.
\end{lemma}
\begin{proof}
A component meeting no exception is contained in a component of $A$.
If a component contains at least two exceptions, take a simple path
from any one of them to another. The part between its first two
exceptions has at most $M$ interior vertices, all in one component of
$A$. The endpoints are therefore within $R$. Applying this starting
at each exceptional vertex shows that all exceptions in this component
belong to $F_R$. A component meeting exactly one exception contains
only that one exceptional vertex. Thus in either case the number $t$
of exceptions is at most $\max\{1,|F_R|\}$.
Every component of $A$ meeting this component is adjacent to one of
these exceptions: follow a path to any exception and take the first
exception on it. At most $t(K_D-1)$ components of $A$ can be adjacent,
and each contributes at most $M$ vertices. The total is at most
$t[1+(K_D-1)M]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:sieve}]
If $D<1$, all components are singletons. Otherwise obtain
$\mathcal P_D$ from the finite sieve theorem and put
$Q=\prod_{p\in\mathcal P_D}p$ and $M=Q^2$.
Lemma~\ref{lem:periodic} applies to $A=\mathcal A(\mathcal P_D)$.
Let $E$ be the irreducible elements outside $A$. If an irreducible
$\alpha$ is divisible by one of the selected nonunits $\pi_p$ or
$\overline{\pi_p}$, the quotient must be a unit. Thus
\[
 E\subseteq\{\alpha:n(\alpha)\in S\},\qquad
 S=\{p,-p:p\in\mathcal P_D\}.
\]
This argument uses irreducibility alone, not unique factorization.
Apply Lemmas~\ref{lem:close-pairs} and~\ref{lem:restore}. For example,
with $R=(Q^2+1)D$, the finite number
\[
 B_{K,D}=\max\!\left\{Q^2,
 \max\{1,2|S|^2(K_R-1)\}[1+(K_D-1)Q^2]\right\}
\]
is a valid bound. Its dependence on the sieve is explicit; the finite
sieve itself is obtained at a nonexplicit sufficiently large scale.
\end{proof}

\section{Arithmetic, walks, and entropy}\label{sec:preliminaries}

We record the conventions needed to sample a fixed walk and to compare
the resulting residue distributions. All logarithms are natural.
The notation \(A\ll_{K,D} B\) means \(A\le c_{K,D} B\) with a constant depending
only on \(K,D\); \(A\asymp_{K,D} B\) means both inequalities.
Constants may depend on the fixed field $K$ unless stated to be absolute. Asymptotic statements about
a collection of walks or starting times will always be uniform over
that collection.

\subsection{Principal split primes and the arithmetic interfaces}
We use the ideal-theoretic Chinese remainder theorem, multiplicativity
of ideal norms, and the relation between principal ideal norm and
field norm; see~\cite[Sections 1, 3, and 4]{MilneANT}.
For every $p\in\mathcal P_K^{\mathrm{pr}}$ the distinct ideals
$\mathfrak p_p=(\pi_p)$ and $\overline{\mathfrak p_p}=(\overline{\pi_p})$
are maximal, have norm $p$, and are comaximal. Their product and
intersection equal $(p)$. Also
$\mathcal O_K/(\pi_p)\cong\mathbb F_p$ and $N(\pi_p)=p$.
The residue ring is a field, so $\pi_p$ is a prime element even in a
non-UFD. We refer to selecting either of the two conjugate factors as
a \emph{sign}; selections at distinct primes are independent and fair.

Here are the precise interfaces needed later.
\begin{enumerate}
\item If $\pi_p\mid v$ and $\overline{\pi_p}\mid v$, then
$v\in(p)$; in an integral basis both coefficients of $v$ are divisible
by $p$. In particular this cannot happen to a primitive lattice vector.
\item The map $\mathbb Z\to\mathcal O_K/(\pi_p)\cong\mathbb F_p$
has kernel $p\mathbb Z$. Hence for $a\in\mathbb Z$,
$\pi_p\mid a$ if and only if $p\mid a$.
\item Every nonzero $v$ divisible by $\pi_p$ has
$p\le N(v)\le|v|^2$, and therefore $|v|\ge\sqrt p$.
\item Multiplication by $\gamma$ has determinant $n(\gamma)$
on the integral-basis coefficient space and on its real scalar extension.
For embedded lattice vectors this gives
\[
 \det(\Phi(\gamma u),\Phi(\gamma v))
   =n(\gamma)\det(\Phi u,\Phi v).
\]
Since lattice determinants belong to $c_K\mathbb Z$, common divisibility
of $w,w'$ by $\gamma$ implies
$\det(\Phi w,\Phi w')\in c_KN(\gamma)\mathbb Z$.
\item Prime ideals over different rational primes are comaximal.
Thus if a vector belongs to all of a collection of selected principal
prime ideals, their product divides it. The product of their norms is
at most the absolute norm of the nonzero vector. This conclusion uses
comaximal ideals and multiplicativity of norm, not a UFD factorization.
\end{enumerate}

For completeness, the prime supply follows from the ordinary Hilbert
class field $H_K$; see~\cite[Introduction, Theorem 0.4; Chapter V,
Example 3.9]{MilneCFT}. Uniqueness and invariance under conjugation imply
$H_K/\mathbb Q$ is Galois, and $[H_K:\mathbb Q]=2h_K$.
An unramified rational prime splits completely in $H_K$ precisely when
it splits in $K$ and its prime ideals in $K$ are principal, by the
Artin isomorphism $\operatorname{Cl}(K)\cong\operatorname{Gal}(H_K/K)$.
Chebotarev in its natural-density form
\cite[Definition 8.30, Theorem 8.31, and Corollary 8.32]{MilneANT}
therefore gives natural density
$\delta_K=1/(2h_K)$ for $\mathcal P_K^{\mathrm{pr}}$; equivalently use
the principal-density formula in~\cite[Theorem 1.3]{PrincipalDensity}.
Neither a GRH assumption nor totally positive generators are needed.

For $T>1$ set
\[
 \mathcal B_T=\mathcal P_K^{\mathrm{pr}}\cap[T,2T],\quad
 k_T=|\mathcal B_T|,\quad
 L_T^*=k_T^{-1}\sum_{p\in\mathcal B_T}\log p.
\]
Natural density and the rational prime number theorem give the counting
asymptotic $\pi_{\mathrm{pr}}(x)\sim\delta_K x/\log x$.
Subtracting it at $2T$ and $T$ (and allowing a possible endpoint prime)
proves
\begin{equation}\label{eq:prime-count}
 k_T=(\delta_K+o_K(1))\frac{T}{\log T},\qquad
 \log T\le L_T^*\le\log(2T).
\end{equation}
All uses have $T$ large enough that $k_T>0$. For one batch write
$k,L_*$ for $k_T,L_T^*$. Only fixed-field, fixed-ratio intervals occur;
all lower thresholds may depend on $K$ but are uniform over walks.
In the Gaussian case the same counting input follows from the prime
number theorem for arithmetic progressions~\cite{Selberg}.
Appendix~\ref{sec:formal-supply} explains the weaker, directly formalized
prime-supply statement used by the accompanying Lean proof.

\subsection{Entropy conventions}

For a finite variable \(X\) with law \(p\),
\(H(X)=-\sum_xp(x)\log p(x)\), with \(0\log0=0\).
We use conditional entropy and conditional mutual information in
their usual finite-alphabet forms:
\[
I(X;Y\mid Z)=H(X\mid Z)-H(X\mid Y,Z).
\]
Standard identities and inequalities may be found in
Cover and Thomas~\cite[Chapter 2]{CoverThomas}.
When residue maps are selected randomly, we first fix those maps
and compute entropy in the walk-sampling experiment; only afterward
do we average over the maps.
An expectation outside an entropy in this usage is an average of
entropies, not the entropy of a mixture that includes the map choices.

For laws \(p,q\) on a finite set, put
\(\TV(p,q)=\frac12\sum_x|p(x)-q(x)|\).
Relative entropy is
\(D_{\mathrm{KL}}(p\Vert q)=\sum_xp(x)\log(p(x)/q(x))\),
with the usual value \(+\infty\) if \(q\) vanishes where \(p>0\).
In particular, on an alphabet of size \(a\),
\[
D_{\mathrm{KL}}(p\Vert\mathrm{Unif})=\log a-H(p),
\qquad D_{\mathrm{KL}}(p\Vert q)\ge2\TV(p,q)^2.
\]
The second inequality is Pinsker's inequality in natural logarithms
\cite[Lemma 11.6.1]{CoverThomas}.

For completeness, let $P,Q$ be finite probability laws and put
\(B=\{x:P(x)>Q(x)\}\), \(u=P(B)\), and \(v=Q(B)\).
The log-sum inequality, from convexity of \(t\log t\), gives
\[
 D_{\mathrm{KL}}(P\Vert Q)
 \ge D_{\mathrm{KL}}(\operatorname{Ber}(u)\Vert
                          \operatorname{Ber}(v)).
\]
Here $\operatorname{Ber}(u)$ is the Bernoulli law with success probability $u$.
As a function of \(u\), the expression on the right has value and
first derivative zero at \(u=v\), and second derivative
\(1/[u(1-u)]\ge4\). It is therefore at least
\(2(u-v)^2=2\TV(P,Q)^2\), with boundary cases by continuity.

We shall also use \(h(u)=-u\log u-(1-u)\log(1-u)\) for binary entropy,
with its continuous values at \(0\) and \(1\).

\subsection{Sampling a deterministic walk}

Fix \(D\ge1\) and an infinite deterministic sequence
\((z_t)_{t\ge0}\) of distinct points of \(\mathcal O_K\), with
\(|z_{t+1}-z_t|\le D\).
A random time is a finitely supported nonnegative integer-valued
variable. All later sampling procedures produce such times.
The walk itself is never assigned a probability law.

Recall the increment bound
\[
K_D=|\{u\in\mathcal O_K:|u|\le D\}|.
\]
This includes the zero vector; although a self-avoiding walk never
uses it as an increment, this harmless upper bound simplifies notation.

\begin{lemma}[Displacement entropy]\label{lem:displacement}
If \(T_0,T_1\) are jointly distributed finite random times and
\(|T_1-T_0|\le n\) almost surely, then
\[
H(z_{T_1}-z_{T_0})\le2\log(n+1)+O_{K,D}(1).
\]
The same bound holds conditionally on any event or variable under
which the time-difference bound still holds.
If \(F\) is any finite vector of residue maps, then
\[
H(F(z_{T_1}))\ge H(F(z_{T_0}))-H(z_{T_1}-z_{T_0}).
\]
\end{lemma}
\begin{proof}
The displacement lies in a disk of radius \(Dn\), which contains at
most \(C_{K,D}(n+1)^2\) lattice points. Entropy is at most the logarithm
of support size. For the last assertion, \(F(z_{T_0})\) is determined
by \(F(z_{T_1})\) and the displacement. The chain rule and
subadditivity give the claimed inequality.
\end{proof}

\subsection{Continuity and short lists}

\begin{lemma}[Continuity]\label{lem:continuity}
If two laws of \((X,Y)\), on the same finite product alphabet, have
total variation at most \(\epsilon\le1/2\), and the product alphabet
has at most \(a\) elements, then
\[
|H(X\mid Y)-H(\widetilde X\mid\widetilde Y)|
\le 2h(\epsilon)+2\epsilon\log a.
\]
\end{lemma}
\begin{proof}
For the unconditional continuity estimate, see Zhang~\cite[Eq.~(4)]{Zhang}
and the maximal-coupling proof in~\cite[Theorems~2--3]{Sason}.
A coupling with mismatch probability equal to total variation yields
\(|H(U)-H(\widetilde U)|\le h(\epsilon)+\epsilon\log a\)
for variables on an alphabet of size at most \(a\).
Apply this once to the joint variables and once to their
\(Y\)-marginals, and subtract.
\end{proof}

The next lemma adapts the error-indicator proof of Fano's inequality
to lists; see~\cite[Theorem 2.10.1]{CoverThomas}.

\begin{lemma}[A short-list entropy bound]\label{lem:list}
Let \(X\) have at most \(a\) values, let \(Y\) be finite data, and let
\(\mathcal L(Y)\) be a list of possible values of \(X\).
If
\[
\Pr\{X\in\mathcal L(Y),\ |\mathcal L(Y)|\le b\}=\rho,
\qquad 1\le b\le a,
\]
then
\[
\log a-H(X\mid Y)\ge \rho\log(a/b)-h(\rho).
\]
\end{lemma}
\begin{proof}
Let $B$ indicate the event in the statement. It is determined by $(X,Y)$,
so the chain rule gives
\[
H(X\mid Y)=H(B\mid Y)+H(X\mid B,Y)
\le h(\rho)+\rho\log b+(1-\rho)\log a.
\]
On $B=1$ the conditional support lies in $\mathcal L(Y)$; otherwise the
full alphabet bound applies. Rearrangement proves the claim.
The event may depend on both $X$ and $Y$; no independence is used.
\end{proof}

\section{Entropy enrichment from a forward segment}\label{sec:geometry}

This section adapts the three geometric and entropy estimates in
\cite[Lemmas 4.1--4.3]{GaussianSource}. The changes are the lattice
covolume, the signed multiplication determinant, and the inequality
$N(v)\le |v|^2$; the sampling argument is the same.

Throughout this section, \(z_0,z_1,\ldots\) is a fixed self-avoiding walk
in \(\mathcal O_K\) with \(|z_{t+1}-z_t|\le D\), where \(D\ge1\).
The walk need not satisfy any congruence restrictions.
Our goal is a forward sampling operation that raises the average
entropy of residue projections. Two geometric estimates supply the
input: a walk segment has many distinct differences, and random signed
products usually separate those differences. We then sample an endpoint
of a uniformly chosen distinct difference. Its residue entropy inherits
both the entropy already present at the starting point and the entropy
created within the segment.

\subsection{How geometry produces many differences}

\begin{lemma}[Many differences]\label{lem:differences}
Let \(E\) consist of the points of a segment of \(n\ge1\) steps of the
walk. Let \(R\) be its diameter, choose a line through two points
realizing that diameter, and let \(W\) be the larger of \(1\) and the
maximum distance of a point of \(E\) from that line. Then, for \(A=RW\),
\[
 c n\le A\le D^2n^2,
 \qquad |E-E|\ge c_{K,D} A,
\]
where \(c>0\) is absolute and \(c_{K,D}>0\) depends only on \(K,D\).
\end{lemma}

\begin{proof}
Let \(p_0,p_1\) be the diameter endpoints. Every point of \(E\) projects
onto the segment \(p_0p_1\): a projection beyond either endpoint would
give a distance greater than \(R\) to the other endpoint.
Thus \(E\) lies in a rectangle of length \(R\) and width \(2W\).
Here \(R\ge W\ge1\). Disjoint disks of radius \(1/3\) about the distinct
lattice points of \(E\) lie in a fixed enlargement of this rectangle.
Its area is \(O(RW)\), proving \(n+1=O(A)\).
The step bound gives \(R\le Dn\) and \(W\le R\), proving the upper bound.

If \(W=1\), subtracting a fixed member of \(E\) gives
\(|E-E|\ge n+1\ge A/D\).
Suppose instead that \(W>1\), and choose \(p_2\in E\) at distance \(W\)
from the diameter line. Put
\[
 a=p_1-p_0,\qquad b=p_2-p_0,\qquad
 \Lambda=\Z a+\Z b.
\]
The flat torus \(\R^2/\Lambda\) has area
\(|\det(a,b)|=RW=A\).
Follow the interpolated walk, in either time direction as necessary,
to obtain paths \(\alpha,\gamma:[0,1]\to\R^2\) from \(p_0\) to \(p_1,p_2\),
respectively. The map
\[
 (s,t)\longmapsto \alpha(s)-\gamma(t)\pmod{\Lambda}
\]
descends to a continuous map from the parameter torus
\([0,1]^2/\!\sim\) to \(\R^2/\Lambda\): opposite edges agree because
the respective endpoint differences are \(a\) and \(-b\).
Homotoping both paths to their straight segments while keeping their
endpoints fixed shows that this map has degree \(-1\), with the target
oriented by \(a,b\). In particular it is onto.
Indeed, a map omitting a point factors through a punctured torus,
whose second homology is zero, and therefore has degree zero.
These are the standard homological properties of degree;
see~\cite[Section 3.3, Theorem 3.26(a), Proposition 3.29, and Exercise 7]{Hatcher}.

Every interpolated point is within distance \(D\) of a vertex of its
walk edge. Consequently the images of \(E-E\), with disks of radius
\(2D\) about them, cover the target torus.
Each such projected disk has area at most \(4\pi D^2\), regardless of
overlap or wrapping around the torus. Hence
\[
 A\le 4\pi D^2 |E-E|,
\]
as required.
\end{proof}

\subsection{Separating differences with randomly chosen factors}

Many distinct differences give high projected entropy only if reduction
separates them. The next lemma excludes collisions by ruling out nonzero
multiples in a rectangle containing differences of differences.
Recall that a \emph{sign choice} over a split rational prime means
selecting one of its two conjugate selected prime factors, with equal probability.

\begin{lemma}[A randomly signed product avoids a thin rectangle]
\label{lem:rectangle}
Let \(p_1,\ldots,p_r\) be distinct primes of \(\mathcal P_K^{\mathrm{pr}}\),
all in \([T,2T]\), where \(T\ge5\), and put \(P=\prod_i p_i\).
Let \(Q\) be an origin-centered rectangle of half-lengths
\(R_1\ge W_1\ge1\), in any orientation.
Suppose
\[
 R_1W_1\le P^{1-d},\qquad 0<d<\tfrac14.
\]
There are absolute positive constants \(c,C,C_0\) such that, if
\(d^3r\ge C_0\), independent sign choices satisfy
\[
 \Pr\left\{Q\cap\Bigl(\prod_{i=1}^r\pi_i\Bigr)\mathcal O_K
                      \ne\{0\}\right\}
 \le C e^{-c d^3r}.
\]
\end{lemma}

\begin{proof}
Call a sign vector bad if it has a nonzero witness in \(Q\).
We group bad sign vectors by the lines containing their witnesses.
Nearby sign vectors will have the same line, whereas a fixed line will
occur for only a small fraction of signs. A cube expansion estimate
then combines these facts without counting the possible lines.

\paragraph{Nearby signs have collinear witnesses.}
We first show that witnesses belonging to nearby bad sign vectors lie
on a common line through zero.
If two sign vectors differ in \(h\le dr/4\) coordinates, the product
\(c_*\) of their common selected prime factors has
\[
 N(c_*)\ge P/(2T)^h.
\]
Here and below determinants mean determinants of the embedded plane vectors.
For corresponding witnesses \(w=c_*u\) and \(w'=c_*v\),
\[
 \det(w,w')=n(c_*)\det(u,v)\in c_KN(c_*)\Z.
\]
On the other hand, \(|\det(w,w')|\le2R_1W_1\le2P^{1-d}\).
The logarithm of the ratio between the divisor and this upper bound
is at least
\[
 dr\left(\log T-\tfrac14\log(2T)\right)-\log(2/c_K),
\]
which is positive when \(d^3r\) exceeds a sufficiently large absolute
constant, since \(c_K\ge\sqrt3/2\). The determinant must therefore vanish.
This also applies to two witnesses for the same sign vector, so every
bad sign vector has a unique witness line.

\paragraph{A fixed line is unlikely.}
Fix a line through zero with primitive lattice direction
\(v\in\mathcal O_K\setminus\{0\}\), meaning that its two coefficients
in a fixed integral basis are relatively prime.
Its lattice points are precisely the integer multiples \(a v\),
\(a\in\Z\). Define
\[
 P_\sigma(v)=\prod_{\pi_i\mid v}p_i
\]
for sign vector \(\sigma\). If \(\pi_i\nmid v\) and
\(\pi_i\mid a v\), then \(\pi_i\mid a\), and for the rational integer
\(a\) this is equivalent to \(p_i\mid a\).
Thus any nonzero witness on this line has length at least
\[
 |v|\,P/P_\sigma(v).
\]
Primitivity of the two integral-basis coefficients of \(v\) implies that at most
one factor over any \(p_i\) divides \(v\). Moreover, the norm of the
product of all such eligible factors is at most \(N(v)\le|v|^2\).
It follows that
\[
 \E_\sigma\log P_\sigma(v)\le\tfrac12\log N(v)\le\log|v|.
\]
Every point of \(Q\) has length at most \(\sqrt2R_1\), and
\(R_1\le P^{1-d}\). Existence of a witness on the fixed line therefore
requires
\[
 \log P_\sigma(v)\ge\log|v|+d\log P-\log\sqrt2.
\]
The random variable on the left is a sum of independent variables,
each of range at most \(\log(2T)\). Hoeffding's inequality
\cite[Theorem 2, Eq.~(2.6)]{Hoeffding} gives, after increasing \(C_0\) if needed,
\begin{equation}\label{eq:line-tail}
 \Pr_\sigma\{\text{a witness lies on the fixed line}\}
 \le \exp(-c_0d^2r)
\end{equation}
for an absolute \(c_0>0\). Here we used
\(\log P\ge r\log T\) and the bounded ratio
\(\log(2T)/\log T\).

\paragraph{Separated line classes have disjoint enlargements.}
The fixed-line bound alone does not control the number of possible lines.
We combine it with the separation of their sign classes using the cube's
isoperimetric inequality. For completeness, the
elementary estimate we need is
\begin{equation}\label{eq:cube-boundary}
 |\partial_E S|\ge |S|\log_2(2^r/|S|)
 \qquad(\varnothing\ne S\subseteq\{0,1\}^r).
\end{equation}
Here \(\partial_E S\) consists of cube edges with exactly one endpoint
in \(S\). For the classical result see~\cite{Harper}; the exact
form used here is stated in~\cite[Corollary~1.2]{EllisCube}.
The bound follows by induction on \(r\), starting with the one-vertex
cube, and with empty contributions interpreted as zero. If the two half-cubes contain
\(a|S|\) and \((1-a)|S|\) members of \(S\), their internal boundary
estimates sum to
\[
 |S|\bigl(r-1-\log_2|S|+h_2(a)\bigr),
\]
where \(h_2\) is binary entropy in bits. At least
\(|1-2a||S|\) edges cross between a member and a nonmember in the two
halves. The inequality
\(h_2(a)\ge1-|1-2a|\), obtained from concavity on each half of
\([0,1]\), proves \eqref{eq:cube-boundary}.
Since an outside vertex has at most \(r\) incident boundary edges,
the outside vertex boundary has size at least
\[
 \frac{|S|}{r}\log_2(2^r/|S|).
\]

For each relevant line \(\ell\), let \(S_\ell\) be its nonempty set
of bad sign vectors. The unique witness line proved above makes these
sets a partition of all bad sign vectors. There are only finitely many such lines, since \(Q\) contains
finitely many lattice points. Distinct \(S_\ell\)'s have Hamming
distance greater than \(dr/4\), by the first part of the proof.
Consequently their Hamming neighborhoods of radius
\(h=\lfloor dr/10\rfloor\) are disjoint.
By \eqref{eq:line-tail}, each \(S_\ell\) has relative size at most
\(e^{-c_0d^2r}\).
As long as an enlarging set has relative size at most
\(e^{-c_0d^2r/2}\), each one-step enlargement increases its size by a
factor at least \(1+c_1d^2\). After \(h\) steps this gives a factor
at least \(e^{c_2d^3r}\).
If the indicated relative-size threshold is reached earlier, the
growth from the initial size is already at least
\(e^{c_0d^2r/2}\), which is an even stronger bound after adjusting
\(c_2\).
The disjoint enlarged sets have total size at most \(2^r\).
Their original total size is therefore at most
\(2^re^{-c_2d^3r}\), proving the lemma.
\end{proof}

\subsection{From differences to endpoint entropy}

The two geometric estimates now give a sampling operation that can be
iterated. We first specify how entropy is averaged over residue maps;
the same convention will be used throughout the sampling schedule.

Fix a batch \(\mathcal P\) of \(k\) distinct primes \(p\in\mathcal P_K^{\mathrm{pr}}\)
in \([T,2T]\), and write
\[
 L_*=\frac1k\sum_{p\in\mathcal P}\log p.
\]
A signed subset \(\mathcal S\) consists of a subset of distinct primes
from \(\mathcal P\), with one of the two conjugate selected prime factors
chosen for each. Thus its size counts rational primes, and it never
contains both factors of the same prime.
For a finitely supported point variable \(Z\in\mathcal O_K\), define
\[
 F_{\mathcal S}(Z)=(Z\bmod\pi)_{\pi\in\mathcal S},
 \qquad
 f_Z(s)=\E_{\mathcal S}H(F_{\mathcal S}(Z)),
 \quad 0\le s\le k,
\]
where the \(s\) underlying primes are chosen uniformly without
replacement and their signs independently and fairly.
All index choices are independent of the point variables.
Entropy is computed for each fixed signed subset before averaging.

We have
\[
 f_Z(0)=0,\qquad 0\le f_Z(s)\le sL_*.
\]
The function \(f_Z\) is concave on the integer interval.
Indeed, choose a uniform random ordering of the batch and independent
signs. The difference \(f_Z(s+1)-f_Z(s)\) is the average conditional
entropy of the next coordinate given the first \(s\).
Exchangeability of the unexposed coordinates and the fact that
conditioning decreases entropy show that these differences decrease
with \(s\). This is the usual entropy submodularity argument
\cite{CoverThomas}.

Let \(Z=z_\tau\), where \(\tau\) is any finitely supported random time.
For parameters \(U>0\) and \(0<g<10^{-2}\), put
\(n=\lfloor e^{gU}\rfloor\). For an exact time \(t\), write
\[
 E_t=\{z_t,z_{t+1},\ldots,z_{t+n}\}.
\]
Conditional on \(\tau=t\), choose \(h\) uniformly from the set
\(E_t-E_t\), including zero, and then choose one ordered pair
\((X,Y)\in E_t^2\) with \(X-Y=h\) by a fixed deterministic rule.
Thus differences, not ordered pairs, receive equal weight.
Finally let \(V\) equal \(X\) or \(Y\), each with probability
\(1/2\), using an independent coin. Self-avoidance identifies each
endpoint with a unique walk time in \([t,t+n]\), so this defines a
forward transition of the time law. The transition advances time by
at most \(n\) and uses no prime indices.

\begin{lemma}[Entropy enrichment]\label{lem:enrichment}
Let \(Z=z_\tau\) and \(V\) be the starting point and sampled endpoint
in the preceding transition for a fixed self-avoiding \(D\)-step walk.
Set
\[
 q=\lfloor U/L_*\rfloor,\qquad b=\lfloor g^2U/L_*\rfloor.
\]
Consider any asymptotic family in which \(K,D\) are fixed,
\(T\to\infty\), \(q\le k\), and
\[
 \frac{g^C U}{\log T}\longrightarrow\infty
 \quad\text{for every fixed }C>0.
\]
Uniformly over the walks, batches, and starting-time laws,
\begin{equation}\label{eq:enrichment}
 \frac{f_V(b)}{bL_*}
 \ge \frac12\left(1+\frac{f_Z(q)}{qL_*}\right)-O_{K,D}(g).
\end{equation}
\end{lemma}

The right side retains one half of the starting entropy fraction and
adds one half of the maximal fraction. When successive transitions match
the next input coordinate count to the preceding output count, repetition
therefore drives the entropy deficit downward. Section~\ref{sec:schedule}
will arrange this matching, starting even from a deterministic time.
The error \(O_{K,D}(g)\) is uniform; choosing the scale large enough permits
\(g\) to decrease as well.

\begin{proof}
The regime ensures \(1\le b<q\) for sufficiently large parameters.
We first show that a fresh difference coordinate has nearly maximal
entropy even after the endpoint prefixes are known. We then use the
entropy chain rule to retain the contribution from \(Z\).

\paragraph{Entropy of one further difference coordinate.}
Choose a uniform signed set \(\mathcal Q\) of size \(q\), and within it
a uniform signed prefix \(\mathcal S\) of size \(b\). Write
\[
 B_x=F_{\mathcal S}(X),\qquad B_y=F_{\mathcal S}(Y),\qquad h=X-Y.
\]
If \(j\) is a uniform remaining signed coordinate and
\(h_j=F_j(h)\), we first prove
\begin{equation}\label{eq:difference-coordinate}
 \E_{\mathcal Q,\mathcal S,j}H(h_j\mid B_x,B_y)
 \ge (1-O_{K,D}(g))L_*.
\end{equation}

Fix an exact base time \(\tau=t\) with positive probability, and use \(A\) from
Lemma~\ref{lem:differences} for its segment. That lemma gives
\[
 gU-O_{K,D}(1)\le\log A\le2gU+O_{K,D}(1).
\]
Put
\[
 r=\left\lceil(1+10g)\frac{\log A}{L_*}\right\rceil.
\]
For sufficiently large parameters,
\(gq/2\le r\le3gq\le q-b\).
Choose a uniform size-\(r\) subset \(\mathcal J\) of the remaining
coordinates. Averaging over \(\mathcal Q,\mathcal S\), its underlying
primes form a uniform sample of size \(r\) from the batch.
Their log-product has mean \(rL_*\) and variance \(O(r)\), since
the values \(\log p\) lie in an interval of length \(\log2\) and
sampling is without replacement. Hence
\begin{equation}\label{eq:product-concentration}
 \Pr\left\{\sum_{p\in\mathcal J}\log p
                 <(1+5g)\log A\right\}
 =O\left(\frac1{g^2rL_*^2}\right).
\end{equation}

In coordinates along the diameter rectangle, differences of
differences from the segment lie in an origin-centered rectangle
of half-lengths \(4R,4W\), whose product is \(16A\).
On the complementary event in \eqref{eq:product-concentration},
writing \(P=\prod_{p\in\mathcal J}p\), we have
\[
 P^{1-g}\ge A^{(1+5g)(1-g)}\ge A^{1+3g}>16A
\]
for sufficiently large parameters. Lemma~\ref{lem:rectangle},
with \(d=g\), shows that reduction in the coordinates
\(\mathcal J\) is injective on the difference set, except with
additional probability \(O(e^{-cg^3r})\).
Let
\[
 \epsilon=O\left(\frac1{g^2rL_*^2}+e^{-cg^3r}\right)
\]
be the total exceptional probability.

Here all errors are uniform in the exact base time.
Indeed \(r\) is bounded above and below by constant multiples of
\(gU/L_*\), while \(L_*\) is comparable to \(\log T\).
The assumed regime implies
\[
 \frac1{gq}=o(g),\qquad
 \frac1{g^2rL_*^2}=o(g),\qquad
 g^3r/\log(1/g)\longrightarrow\infty
\]
when \(g\to0\); for \(g\) bounded away from zero the last assertion
is replaced simply by \(g^3r\to\infty\).
For example, the condition with \(C=5\) makes
\(g^3r\) larger than an unbounded multiple of \(1/g\).
Thus \(\epsilon=o(g)\), ceiling errors are \(o(g)\) relatively,
and \(g\log A\to\infty\), as used above.

On a good choice of \(\mathcal J\), uniformity on the distinct
differences and injectivity give
\[
 H(F_{\mathcal J}(h)\mid\tau=t)\ge\log A-O_{K,D}(1).
\]
Conditioning additionally on \(B_x,B_y\) costs at most
\(2b\log(2T)\). Averaging the fixed-index entropies therefore yields
\[
 \E_{\mathcal Q,\mathcal S,\mathcal J}
 H(F_{\mathcal J}(h)\mid B_x,B_y,\tau=t)
 \ge (1-\epsilon)(\log A-O_{K,D}(1))-2b\log(2T).
\]
For every fixed index choice, conditional subadditivity gives
\[
 H(F_{\mathcal J}(h)\mid B_x,B_y,\tau=t)
 \le\sum_{j\in\mathcal J}H(h_j\mid B_x,B_y,\tau=t).
\]
Consequently,
\[
 \frac1r\E_{\mathcal Q,\mathcal S,\mathcal J}
 H(F_{\mathcal J}(h)\mid B_x,B_y,\tau=t)
 \le \E_{\mathcal Q,\mathcal S,j}
 H(h_j\mid B_x,B_y,\tau=t),
\]
where \(j\) is uniform among the remaining coordinates.
This remains true although \(r\) depends on \(t\): at this stage
\(t\) is fixed, and every member of the uniform \(\mathcal J\)
has the same uniform remaining-coordinate marginal.
Since
\[
 \frac{\log A}{rL_*}\ge1-O(g),\qquad \frac br=O(g),
\]
we obtain the right side of \eqref{eq:difference-coordinate},
still with the extra conditioning \(\tau=t\).
Averaging over \(t\), and then removing the conditioning on \(\tau\),
proves \eqref{eq:difference-coordinate}.

\paragraph{Retaining the starting entropy.}
We have established near-maximal entropy for a further coordinate of
\(h=X-Y\), after revealing the endpoint prefixes.
It remains to turn that information into endpoint entropy while keeping
the contribution from the starting law.
For fixed index choices, the pair
\((F_j(X),F_j(Y))\) is equivalent to \((h_j,F_j(X))\).
The entropy chain rule and conditioning inequalities give
\begin{align}
 H(h_j\mid B_x,B_y)
 &=H(F_j(X),F_j(Y)\mid B_x,B_y)
       -H(F_j(X)\mid B_x,B_y,h_j) \notag\\
 &\le H(F_j(X)\mid B_x)+H(F_j(Y)\mid B_y)
       -H(F_j(X)\mid B_x,B_y,h).
 \label{eq:enrichment-chain}
\end{align}
In particular the last conditioning is on the entire difference
\(h\), not just on \(h_j\); using it decreases the subtracted
entropy and preserves the displayed inequality.
Summing these subtracted entropies over the \(q-b\) remaining
coordinates gives at least
\[
 H(F_{\mathcal Q}(X)\mid B_x,B_y,h),
\]
because the prefix coordinates are already known from \(B_x\).
Its average is at least
\[
 f_X(q)-2b\log(2T)-H(h).
\]
Also \(F_{\mathcal Q}(Z)\) is determined by
\(F_{\mathcal Q}(X)\) and \(X-Z\), so
\[
 f_X(q)\ge f_Z(q)-H(X-Z).
\]
Both \(h\) and \(X-Z\) are lattice displacements of length at most
\(Dn\). The counting bound of Lemma~\ref{lem:displacement} gives
\[
 H(h)+H(X-Z)\le4\log(n+1)+O_{K,D}(1)=O_{K,D}(gU).
\]
Consequently the average contribution of the subtracted term in
\eqref{eq:enrichment-chain} is at least
\[
 \frac{f_Z(q)-O_{K,D}(gU)}{q-b}
 \ge \frac{f_Z(q)}q-O_{K,D}(g)L_*.
\]

The averages of the first two terms on the right side of
\eqref{eq:enrichment-chain} are, respectively,
\(f_X(b+1)-f_X(b)\) and \(f_Y(b+1)-f_Y(b)\).
Combining with \eqref{eq:difference-coordinate} proves
\[
 [f_X(b+1)-f_X(b)]+[f_Y(b+1)-f_Y(b)]
 \ge L_*+\frac{f_Z(q)}q-O_{K,D}(g)L_*.
\]
Concavity and \(f_X(0)=f_Y(0)=0\) bound these forward differences
above by \(f_X(b)/b\) and \(f_Y(b)/b\).
Finally, concavity of entropy under a mixture gives
\(f_V(b)\ge\frac12(f_X(b)+f_Y(b))\).
Dividing by \(bL_*\) proves \eqref{eq:enrichment}.
\end{proof}

\section{Coverage from shared continuation data}\label{sec:transfer}
We use the shared-conditioning and coverage-transfer argument of
\cite[Lemma 5.1 and Theorem 5.2]{GaussianSource}.
The geometric argument provides joint residue entropy. Before choosing a
schedule of geometric operations, we prove the coverage principle that
will determine what the schedule must supply. The principle uses only
finite abelian residue groups and applies beyond Gaussian arithmetic.

\subsection{One shared conditioning cost}\label{sec:entropy}
We first isolate why a common data vector is useful. If one separately
conditioned on data chosen for each coordinate, its entropy cost would
be paid once per coordinate. A single vector can instead be paid for
once in the joint entropy, then distributed over the coordinates.

Let $\Lambda$ be a lattice, that is, a finitely generated free abelian
group, and let $k\ge1$ be an integer. For $1\le j\le k$ and
$\sigma\in\{+,-\}$ let
\[
 \phi_{j,\sigma}:\Lambda\longrightarrow G_{j,\sigma}
\]
be homomorphisms to finite abelian groups of order $p_j$.
Assume $T\le p_j\le2T$ and $T\ge2$, and put
\[
 \overline L=\frac1k\sum_{j=1}^k\log p_j,\qquad
 \av_c u_c=\frac1{2k}\sum_{j=1}^k\sum_{\sigma\in\{+,-\}}u_{j,\sigma}.
\]
Here $c=(j,\sigma)$ denotes one signed coordinate; write
$p_c=p_j$, $G_c=G_{j,\sigma}$, and $\phi_c=\phi_{j,\sigma}$.
For an integer $1\le s\le k$, choose $s$ distinct indices uniformly and one
independent fair sign at each. Denote this signed subset by $S$, and
write $F_S(Y)=(\phi_c(Y))_{c\in S}$ for a finite $\Lambda$-valued
variable $Y$. The choice of $S$ is auxiliary and independent of every
variable whose entropy is measured. In particular,
$\E_S H(F_S(Y))$ means the average of the entropies for fixed $S$.

\begin{lemma}[One shared conditioning cost]\label{lem:conditioning}
Let $(Y,\calH)$ be any pair of finite variables, with $Y$ taking values
in $\Lambda$, and let $S$ be selected independently as above. If
\[
 \E_S H(F_S(Y))\ge(1-\epsilon)s\overline L,
 \qquad H(\calH)\le\kappa s\overline L,
\]
then
\begin{equation}\label{eq:deficit-upper}
 \av_c[\log p_c-H(\phi_c(Y)\mid\calH)]
 \le(\epsilon+\kappa)\overline L.
\end{equation}
No independence between $Y$ and $\calH$ is required.
\end{lemma}
\begin{proof}
For each fixed $S$, the chain rule and subadditivity give
\[
 H(F_S(Y))-H(\calH)
 \le H(F_S(Y)\mid\calH)
 \le\sum_{c\in S}H(\phi_c(Y)\mid\calH).
\]
Each signed coordinate belongs to $S$ with probability $s/(2k)$.
Averaging and dividing by $s$ shows that the mean conditional entropy
is at least $(1-\epsilon-\kappa)\overline L$. The mean alphabet entropy
is $\overline L$, which proves the assertion.
\end{proof}

We will contradict \eqref{eq:deficit-upper} with the short-list bound
of Lemma~\ref{lem:list}. Its success event may depend on both the residue
and the data; independence of these variables is unnecessary.

\subsection{A transfer from later coverage}
We now mix a family of displacement laws. Each conditional law will
have a probability floor outside a small exceptional set. High joint
entropy of the starting position, together with a small cost for shared
data, will strengthen the exceptional-set bound for the mixture.

Let $A$ be a finite variable, let $y$ map its alphabet to $\Lambda$,
and put $Y=y(A)$. For every value $a$ of $A$, specify a finitely
supported displacement law $\nu_a$ on $\Lambda$. Conditional on $A$,
sample $h_1,\ldots,h_n$ independently with law $\nu_A$, where $n\ge1$
is an integer, and define
\[
 \calH=(h_1,\ldots,h_n),\qquad Z=Y+h_1.
\]
In the walk application, $A$ will record an exact intermediate time,
$Y$ its position, and $\nu_a$ the displacement law from that time to
the terminal position. Here $A$ is simply the finite mixing variable;
its influence on both $Y$ and $\calH$ is retained. The coordinate
subset $S$ used to measure entropy is independent of this whole experiment.

For a variable $X$ in an alphabet of size $p$, say explicitly that it
has $(\tau,\beta)$ coverage when
\begin{equation}\label{eq:coverage-definition}
 \#\{u:\Prb(X=u)<\tau/p\}<p^{1-\beta}.
\end{equation}
The strict inequality concerns the number of exceptional residues;
no claim is made that this set is empty.

The transfer below lowers the probability floor from $\tau'$ to $\tau$,
but improves the exceptional-set bound from $p^{1-\beta'}$ to
$p^{1-\beta}$, with $\beta\ge\beta'$. The exceptional sets of the
conditional laws may vary with $a$, so mixing them does not directly
give this improved bound. The theorem asks for three inputs: coverage
for each conditional law, a joint entropy budget that
can absorb the common data, and enough independent trials to make the
candidate lists small.

\begin{theorem}[One-step coverage transfer]\label{thm:transfer}
Use the signed coordinates and the experiment just defined, with
integers $1\le s\le k$ and $n\ge1$. Let
\[
 0<\tau\le3/8,\quad 0<\delta\le1/64,\quad
 \tau'=\tau+4\delta,\quad 0<\beta'\le\beta<1,
 \quad 0<\eta\le1,\quad 0\le\eta'\le1.
\]
Suppose that at every $a$ in the support of $A$, all but a fraction at
most $\eta'$ of the signed coordinates have $(\tau',\beta')$ coverage
for $\phi_c(y(a)+h_1)$ under the law conditional on $A=a$.
Assume also
\begin{align}
 \E_S H(F_S(Y))&\ge(1-\epsilon)s\overline L,
 &H(\calH)&\le\kappa s\overline L,\label{eq:transfer-entropy}\\
 \eta'&\le\eta\delta/100,
 &\epsilon+\kappa&\le\eta\delta\beta'/16,\label{eq:transfer-budget}
\end{align}
where $\epsilon,\kappa\ge0$. Finally, for every coordinate size $p=p_j$,
assume
\begin{align}
 p\exp(-\delta^2np^{-\beta}/2)&\le\delta/100,
 &\delta^{-1}&<p^{\beta'/2},\label{eq:transfer-size}\\
 \log(2e/\delta)&\le(\beta'/4)\log T.\label{eq:transfer-log}
\end{align}
Then all but a fraction at most $\eta$ of the coordinates have
$(\tau,\beta)$ coverage for $\phi_c(Z)$.
\end{theorem}

\begin{proof}
Call a coordinate deficient if its terminal law $\phi_c(Z)$ fails
\eqref{eq:coverage-definition}. Suppose their fraction is
$\theta>\eta$. For each deficient coordinate of size $p$ choose
\[
 K_c\subseteq\{u:\Prb(\phi_c(Z)=u)<\tau/p\},
 \qquad |K_c|=u_p:=\lceil p^{1-\beta}\rceil.
\]
Such a set exists, and $1\le u_p\le p$.
Using the same data $\calH$ for all coordinates, define
\begin{equation}\label{eq:list-definition}
 \calL_c(\calH)=\left\{x\in G_c:
 \sum_{\ell=1}^n\mathbf1_{\{x+\phi_c(h_\ell)\in K_c\}}
 \le n(\tau+\delta)u_p/p\right\}.
\end{equation}
We will show that the true residue belongs to this list often, but
that the list is small on average over deficient coordinates.

\paragraph{The true residue is often on the list.}
Every $Y+h_\ell$ has the same law as $Z$. The expectation of the count
in \eqref{eq:list-definition} at $x=\phi_c(Y)$ is therefore at most
$n\tau u_p/p$. Markov's inequality gives
\begin{equation}\label{eq:true-list}
 \Prb\{\phi_c(Y)\in\calL_c(\calH)\}
 \ge1-\frac{\tau}{\tau+\delta}
 =\frac\delta{\tau+\delta}\ge\delta.
\end{equation}
This step uses only the common one-trial marginal, not independence
of the trials before conditioning on $A$.

\paragraph{Coverage at the next checkpoint makes the list small.}
Fix $A=a$ and a coordinate whose conditional terminal law has
$(\tau',\beta')$ coverage. Translation by $\phi_c(y(a))$ shows that
the conditional law of $\phi_c(h_\ell)$ gives probability at least
$\tau'/p$ outside a set $E_{a,c}$ of size less than $p^{1-\beta'}$.
In any finite abelian group,
\[
 \sum_{x\in G_c}|(K_c-x)\cap E_{a,c}|=u_p|E_{a,c}|.
\]
Hence, except for at most $|E_{a,c}|/\delta$ candidates $x$,
\[
 |(K_c-x)\cap E_{a,c}|\le\delta u_p.
\]
For every other $x$, each conditional trial has hit probability at least
\[
 \tau'(1-\delta)u_p/p
 \ge(\tau+2\delta)u_p/p=:\lambda.
\]
Indeed $(\tau+4\delta)(1-\delta)-(\tau+2\delta)
=\delta(2-\tau-4\delta)>0$.

The count for such an $x$ stochastically dominates
$\operatorname{Bin}(n,\lambda)$, because its trials are independent
conditional on this exact $a$. The multiplicative lower-tail estimate
\cite[Exercise 8, p.~13]{Lugosi}, a standard concentration bound
(see also~\cite{BLM}), gives
\[
 \Prb\{\operatorname{Bin}(n,\lambda)
       \le n(\lambda-\delta u_p/p)\}
 \le\exp\!\left(-\frac{n(\delta u_p/p)^2}{2\lambda}\right)
 \le\exp(-\delta^2np^{-\beta}/2).
\]
For completeness, if $B\sim\operatorname{Bin}(n,\lambda)$ and
$0<v<1$, then
$\E e^{-tB}\le\exp(n\lambda(e^{-t}-1))$.
Markov's inequality with $t=-\log(1-v)$ bounds
$\Prb\{B\le(1-v)n\lambda\}$ by
$\exp[-n\lambda(v+(1-v)\log(1-v))]\le\exp(-n\lambda v^2/2)$.
Apply this with $v=\delta/(\tau+2\delta)$; the last inequality in the
displayed bound uses $u_p/p\ge p^{-\beta}$ and
$\tau+2\delta<1$.

A union bound over the at most $p$ candidates now shows that, with
conditional probability at least $1-\delta/100$, the list contains
only the exceptional candidates. By \eqref{eq:transfer-size}, their
number is less than
\[
 \delta^{-1}p^{1-\beta'}<p^{1-\beta'/2}.
\]
In particular,
\begin{equation}\label{eq:small-list}
 \Prb\{|\calL_c(\calH)|>p^{1-\beta'/2}\mid A=a\}
 \le\delta/100
\end{equation}
whenever this coordinate has the required coverage at $a$.

We have used next-checkpoint coverage only after fixing its exact value.
It remains to average over that value without assuming that a coordinate
deficient now is necessarily covered at the next checkpoint.

\paragraph{Averaging yields too much conditional information.}
At each $a$, the fraction of coordinates without the required coverage
is at most $\eta'$. Averaging first over $A$ and then over the
$\theta$ fraction of deficient coordinates, the mean probability of
such a failure is at most
\[
 \eta'/\theta<\delta/100.
\]
Let
\[
 a_c=\Prb\{\phi_c(Y)\in\calL_c(\calH),\quad
                  |\calL_c(\calH)|\le p_c^{1-\beta'/2}\}.
\]
Equations~\eqref{eq:true-list} and \eqref{eq:small-list} imply that its
mean $\overline a$ over the deficient coordinates satisfies
\[
 \overline a\ge\delta-\delta/100-\eta'/\theta\ge\delta/2.
\]
Lemma~\ref{lem:list} gives, for each of these coordinates,
\[
 \log p_c-H(\phi_c(Y)\mid\calH)
 \ge a_c(\beta'/2)\log p_c-h(a_c).
\]
Concavity of $h$ and $h(u)\le u\log(e/u)$ give
\[
 \av_{c\ \mathrm{deficient}}h(a_c)
 \le h(\overline a)
 \le\overline a\log(2e/\delta).
\]
After averaging and applying \eqref{eq:transfer-log}, we obtain
\[
 \av_{c\ \mathrm{deficient}}
 [\log p_c-H(\phi_c(Y)\mid\calH)]
 \ge\frac{\overline a\beta'}4\log T
 \ge\frac{\delta\beta'}8\log T.
\]
Every other conditional entropy deficit is nonnegative. Since
$\overline L\le\log(2T)\le2\log T$ and $\theta>\eta$, the mean over
all coordinates is strictly greater than
\[
 \frac{\eta\delta\beta'}8\log T
 \ge\frac{\eta\delta\beta'}{16}\overline L.
\]
This contradicts Lemma~\ref{lem:conditioning} and
\eqref{eq:transfer-budget}. Thus $\theta\le\eta$.
\end{proof}

The theorem has charged the repeated displacements once, through
$H(\calH)$. Its independence assumption is only conditional on the exact
checkpoint $A$. In the next section the schedule will make the joint
entropy error and this single data cost small enough to transfer coverage
at every step of a backward induction.

\section{A common sampling schedule}\label{sec:schedule}

We retain the three-band schedule and backward coverage induction of
\cite[Section 6]{GaussianSource}, replacing its split-prime density by
$\delta_K$. The Lean implementation uses a different sufficient schedule,
described in Appendix~\ref{sec:formal-schedule}.

The transfer theorem explains what a useful schedule must achieve.
At each checkpoint, the joint residue entropy must be almost maximal,
while the entropy of repeated continuations must be small compared
with that joint entropy. A much more accurate marginal estimate is
needed only at the last checkpoint, where it starts the backward
coverage induction. We now construct one schedule that supplies these
estimates for every prime batch.

The same construction also supplies the inputs needed after coverage
has been established: a persistent joint entropy of order \(T\) for
each batch near \(T\), a smaller total alphabet budget for all preceding
batches, and one common terminal-time law whose small translates are
close in total variation. These requirements have different roles.
The displacement bound pays for information revealed in the coverage
argument; the final translation bound will permit the information costs
of different batches to be added.

Throughout the section, the walk is an arbitrary fixed infinite
self-avoiding \(D\)-step walk. No zero-avoidance assumption is used.
We first give the actual schedule and prove its entropy and displacement
estimates, then apply Theorem~\ref{thm:transfer} to obtain coverage.

\subsection{Choice of constants and scales}

Fix \(D\ge1\), and set
\[
\beta_0=\frac1{200},\qquad e_0=\frac{\beta_0}{50}.
\]
We will first choose a fixed iteration count \(l_0\) and a sufficiently
small constant \(0<g_0<10^{-2}\), depending only on \(K,D,e_0\).
They determine a constant \(c_0>0\); only then do we choose a sufficiently
large fixed \(B>2\). The precise requirements are specified below.
All these constants are fixed before the asymptotic parameter \(M\),
and are independent of the walk and starting time.

Let \(M\) be a positive integer tending to infinity, and put
\[
X_m=100^m\quad(\lceil M/2\rceil\le m\le M).
\]
Use every batch \(\mathcal B_T\) with
\begin{equation}\label{eq:batches}
T=B^j,\quad j\in\Z,\qquad
X_m\le\log T\le1.05X_m
\quad\text{for some }\lceil M/2\rceil\le m\le M.
\end{equation}
The batches are disjoint because \(B>2\).
Write \(T_+=\exp(1.05X_M)\).
For this value of \(M\), the union of all these batches is the finite
prime selection that will be used in Theorem~\ref{thm:sieve}.

Starting at time \(0\) on a fixed infinite self-avoiding \(D\)-step
walk, apply the transition of Lemma~\ref{lem:enrichment} with scales
\(U\) in decreasing order. For each \(m\), use the three bands
in Table~\ref{tab:bands}. In a band with parameter \(g\), start at its
upper endpoint in \(\log U\), and successively subtract
\(2\log(1/g)\) as long as the resulting scale stays in that band.
Equivalently, successive \(U\)'s have ratio \(g^2\).
All randomizations are fresh conditional on the current exact walk time.
No prime subset or sign choice enters these transitions.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Band & Interval for \(\log U\) & Transition parameter\\
\midrule
Top & \([0.8X_m,1.3X_m]\) & \(g_0\)\\
Middle & \([0.20X_m,0.30X_m]\) & \(g_1=e^{-M^3}\)\\
Bottom & \([0.05X_m,0.10X_m]\) & \(g_2=e^{-100M^{20}}\)\\
\bottomrule
\end{tabular}
\caption{The three bands in each scale window. Windows are processed
in decreasing \(m\), and scales decrease within each band.}
\label{tab:bands}
\end{table}

After all transitions in all windows have been performed, add one
independent uniform offset in \(\{0,\ldots,N-1\}\), where
\(N=\lceil T_+^{10}\rceil\).
Denote the resulting random time by \(t_*\).
Thus all batches will be measured at the same time law.

A \emph{checkpoint} is a stage just before a specified transition,
or the terminal stage. It also denotes the random walk time at that
stage. Conditioning on an exact start at a checkpoint means fixing that
walk time and then running the remaining schedule with fresh randomness.
Such conditional experiments are defined at every nonnegative integer
start, whether or not it has positive probability in the experiment
starting from time \(0\).
The term ``exact start'' specifies a new continuation experiment,
not conditioning on an event that may have probability zero.
\begin{lemma}[Future shifts and smoothing]\label{lem:future-shift}
Let \(V\) be a scheduled scale in a band with parameter \(g\).
For all sufficiently large \(M\), the maximum total forward time shift
from the checkpoint before \(V\) to any later checkpoint, including
\(t_*\), is bounded by a deterministic number \(S_V\) satisfying
\[
\log(1+S_V)\le2gV.
\]
Consequently the entropy of its physical displacement is \(O_{K,D}(gV)\),
for every starting law.
Furthermore, conditional on any earlier exact checkpoint start,
\begin{equation}\label{eq:smoothing}
\TV\bigl(\mathcal L(t_*),\mathcal L(t_*+a)\bigr)
\le T_+^{-9}\qquad
(0\le a\le T_+,\ a\in\Z).
\end{equation}
\end{lemma}
\begin{proof}
One may take the deterministic bound
\[
 S_V=N-1+\sum_{U\text{ remaining}}\lfloor\exp(g_U U)\rfloor,
\]
where the sum includes the transition at $V$ and $g_U$ is the parameter
of the band containing $U$. Every summand and the offset length $N$
are fixed by the schedule, before any exact start is chosen. This bounds
the total advance from every such start.
The number of operations is \(O_{g_0}(X_M)=\exp(O_{g_0}(M))\).
A transition at scale \(U\) shifts time by at most \(\exp(gU)\).
Within the same band all future log-lengths are at most \(gV\).
Between successive bands the decrease in \(U\) is at least
\(\exp(cX_m)\) for an absolute \(c>0\), including the passage from
the bottom band for \(m\) to the top band for \(m-1\):
\(0.05X_m-1.3X_{m-1}=0.037X_m\).
This decrease dominates every ratio of transition parameters, because
\(\log(1/g_2)=100M^{20}=o(X_{\lceil M/2\rceil})\).
Thus later bands also have log-length at most \(gV\) for large \(M\).

The logarithm of the final offset length is \(O(X_M)\).
On the other hand, for the least possible scale and parameter,
\[
\log(gV)\ge 0.05X_{\lceil M/2\rceil}-100M^{20},
\]
so \(X_M=o(gV)\), uniformly.
Taking the logarithm of the sum of all remaining lengths adds only
\(O_{g_0}(M)\). The bound \(2gV\) follows, and
Lemma~\ref{lem:displacement} gives the entropy assertion.

Write \(t_*=\widetilde t+U_N\), where \(U_N\) is the final uniform
offset, independent of all earlier choices.
A translate by \(a\le T_+\) changes its law by at most \(a/N\).
Mixtures and deterministic translations do not increase this bound,
including after an earlier exact start is fixed.
This proves \eqref{eq:smoothing}.
\end{proof}

\subsection{Iterating and preserving joint entropy}

For a fixed batch write \(f_Z(s)\) as in Section~\ref{sec:geometry}.
Every use of Lemma~\ref{lem:enrichment} below has \(q\le k_T\).
For each entropy estimate we begin at a scale where
\(q\le k_T\); all subsequent scales in that block are smaller.
The other limiting conditions hold uniformly:
\[
\log U\ge cX_{\lceil M/2\rceil},\qquad
\log(1/g)=O(M^{20}),\qquad
\log\log T=O(M).
\]
In particular \(g^CU/\log T\to\infty\) for every fixed \(C>0\).

Suppose \(l\) successive transitions in one band end just before its
next scale \(V\), and that the initial subset size is at most \(k_T\).
The output size of one transition and the input size of the next are
both exactly \(\lfloor g^2U/L_*\rfloor\).
Writing the normalized entropy deficit as \(d_j\),
Equation~\eqref{eq:enrichment} gives
\(d_{j+1}\le d_j/2+C_{K,D}g\). Since \(d_0\le1\), iteration gives
\(d_l\le2^{-l}+2C_{K,D}g\), and hence
\begin{equation}\label{eq:iterate}
\frac{f_Z(\lfloor V/L_*\rfloor)}
     {\lfloor V/L_*\rfloor L_*}
\ge1-2^{-l}-O_{K,D}(g)
\end{equation}
at that checkpoint.
The same bound, with another \(O_{K,D}(g)\) error, holds at every later
checkpoint. Indeed Lemmas~\ref{lem:future-shift}
and~\ref{lem:displacement} show that the entropy loss at this fixed
subset size is \(O_{K,D}(gV)\), whereas
\(\lfloor V/L_*\rfloor L_*\ge V/2\) for large \(M\).
The argument is uniform for every initial law, including an exact
start fixed before these \(l\) transitions. The later entropies here
are marginal entropies in that experiment; we are not conditioning on
the exact later time, which would determine its walk position.

Set \(a_0=\delta_K/4>0\). Then
\(a_0T/L_*\le k_T\) for large \(T\), by \eqref{eq:prime-count}.
For a batch \(T\) in window \(m\), begin an entropy estimate at the
first top-band scale \(U\le a_0T\).
Its size lies between \(g_0^2a_0T\) and \(a_0T\).
Choose a fixed integer \(l_0\) large enough that
\(2^{-l_0}<e_0/3\), and take \(g_0\) small enough to make the total
error in \eqref{eq:iterate} and its preservation less than \(2e_0/3\).
These choices can be made before \(B\) and \(M\).
Run \(l_0\) transitions and let \(q_T=\lfloor V/L_*\rfloor\) be the
recorded size. All these scales lie in the top band for large \(M\).
At every later checkpoint, for its point variable \(Z\),
\begin{equation}\label{eq:global-entropy}
f_Z(q_T)\ge(1-e_0)q_TL_*,
\qquad q_TL_*\ge c_0T
\end{equation}
with \(c_0>0\) depending only on the fixed choices.
For example any sufficiently small constant below
\(a_0g_0^{2(l_0+1)}/2\) works in the second inequality.

By \eqref{eq:prime-count}, \(k_{T'}\log(2T')\le C T'\).
Since the batches are a subsequence of the geometric progression
\(B^j\), we can now choose \(B>2\) so large that for every used batch
\begin{equation}\label{eq:smaller-alphabet}
\sum_{T'<T}k_{T'}\log(2T')\le e_0c_0T.
\end{equation}
In fact the left side is at most \(CT/(B-1)\).
This completes the fixed-constant choices in the order
\(K,D,e_0\), then \(l_0,g_0,c_0\), then \(B\), and finally \(M\).
The top band has now supplied a batch entropy of order \(T\) that
survives the remaining schedule, and the geometric spacing makes all
smaller residue alphabets inexpensive compared with it. We next build
the more accurate conditional estimates needed for coverage.

\subsection{Intermediate checkpoints and almost uniform marginals}

These checkpoints will transmit coverage backward from an accurate
one-coordinate base case. Their spacing must allow joint entropy to
grow while keeping subsequent displacement data inexpensive.
For each batch \(T\), put
\begin{equation}\label{eq:checkpoint-parameters}
\beta_i=2^{-i}\beta_0,\qquad r_0=\tfrac14,\qquad
r_{i+1}=r_i-2\beta_i.
\end{equation}
Stop at the least \(J=J(T)\) with \(\beta_J\log T\le M^{20}\).
Since \(\beta_0\log T>M^{20}\) for sufficiently large \(M\), we have
\(J\ge1\); minimality then gives
\begin{equation}\label{eq:checkpoint-ranges}
J=O(M),\qquad
M^{20}/2<\beta_J\log T\le M^{20},\qquad
0.23<r_i\le0.25.
\end{equation}
The last assertion follows from
\(r_i=1/4-4\beta_0(1-2^{-i})\).
Let \(A_i\) be the checkpoint just before the first scheduled operation
with \(U\le T^{r_i}\).
All these checkpoints lie in the middle band for this \(m\), since
\[
0.23X_m<r_i\log T\le0.2625X_m.
\]
Its scale is in \((g_1^2T^{r_i},T^{r_i}]\).
Let \(S_i\) be a deterministic upper bound for the remaining time
shift from \(A_i\) supplied by Lemma~\ref{lem:future-shift}, and define
\[
 \mathcal D_i=\{v\in\mathcal O_K:|v|\le DS_i\}.
\]
This set does not depend on the exact start. From every exact start
\(A_i=a\), every possible displacement to any later checkpoint,
including \(z_{t_*}-z_a\), belongs to \(\mathcal D_i\). Since the scale
at \(A_i\) is at most \(T^{r_i}\), lattice-point counting gives
\begin{equation}\label{eq:native-data}
 \log|\mathcal D_i|\le C_{K,D} T^{r_i}.
\end{equation}
Consequently, uniformly in the starting law, for any later checkpoint
\(A\) we have
\begin{equation}\label{eq:checkpoint-displacement}
 H(z_A-z_{A_i})\le C_{K,D} T^{r_i}.
\end{equation}
The common support bound is stronger than a separate conditional entropy
bound at each exact start. It will control the unconditional entropy
of displacement data when the next checkpoint is random.

Fix an exact start at \(A_i\), where \(i<J\), and let
\(Y=z_{A_{i+1}}\).
There is a deterministic subset size \(s_i\), depending on the batch
and the schedule but not on that start, such that
\begin{equation}\label{eq:checkpoint-entropy}
f_Y(s_i)\ge(1-e^{-cM^3})s_iL_*,
\qquad
s_iL_*\ge\exp(r_i\log T-O(M^6))
\end{equation}
for a fixed \(c>0\).
To see this, take \(\lceil M^3\rceil\) iterations starting at \(A_i\).
The first log-scale differs from \(r_i\log T\) by less than \(2M^3\),
and these iterations consume \(O(M^6)\) log-scale.
The starting subset size is at most \(k_T\), since
\(U\le T^{r_i}\le T^{1/4}=o(T)\) and
\(k_TL_*\asymp T\). They fit before \(A_{i+1}\), because
\[
(r_i-r_{i+1})\log T=2\beta_i\log T>2M^{20}.
\]
Equation~\eqref{eq:iterate}, preservation, and \(g_1=e^{-M^3}\)
prove the first bound, and the recorded scale proves the second.

Finally, conditional on any exact start at \(A_J\), proceed to the
bottom band for this \(m\).
Take \(\lceil200M^{20}\rceil\) iterations, recording a subset size \(s\).
Begin at its first scale, which is at most
\(\exp(0.10X_m)=o(T)\), so again the initial subset size is at most
\(k_T\). The required log-scale span is \(O(M^{40})=o(X_m)\), so the
iterations and their recording scale fit in that band. Their deficit, including preservation to \(t_*\),
is at most
\[
2^{-\lceil200M^{20}\rceil}+O_{K,D}(e^{-100M^{20}})
\le e^{-90M^{20}}.
\]
Concavity of \(f\) gives \(f(1)\ge f(s)/s\).
Thus in every such exact-start experiment,
\begin{equation}\label{eq:terminal-entropy}
f_{z_{t_*}}(1)\ge(1-e^{-90M^{20}})L_*.
\end{equation}
Equations~\eqref{eq:checkpoint-entropy} and~\eqref{eq:terminal-entropy}
are the two inputs to the coverage induction: high joint entropy
between checkpoints and an extremely accurate one-coordinate base case.
Figure~\ref{fig:schedule} summarizes the two orders now in play:
sampling moves forward through the schedule, while coverage will be
proved by induction from $A_J$ back to $A_0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >=Latex,font=\small,
  stage/.style={draw,align=center,inner sep=4pt,minimum height=1.05cm},
  proof/.style={draw,align=center,inner sep=4pt,minimum height=0.85cm}]
\node[anchor=west] at (-1.2,1.05)
  {Forward sampling from one window onward};
\node[stage,text width=2.1cm] (top) at (0,0)
  {Top band\\joint entropy};
\node[stage,text width=2.6cm] (mid) at (3.0,0)
  {Middle band\\\(A_0,\ldots,A_J\)};
\node[stage,text width=2.4cm] (bottom) at (6.0,0)
  {Bottom band\\marginals};
\node[stage,text width=3.4cm] (rest) at (9.4,0)
  {Smaller windows\\then uniform offset};
\node[stage,text width=0.8cm] (terminal) at (12.6,0)
  {\(t_*\)};
\draw[->] (top.east) -- (mid.west);
\draw[->] (mid.east) -- (bottom.west);
\draw[->] (bottom.east) -- (rest.west);
\draw[->] (rest.east) -- (terminal.west);

\node[anchor=west] at (-1.2,-1.05)
  {Backward coverage induction for exact-start continuation laws};
\node[proof,text width=2.8cm] (base) at (1.15,-2.02)
  {Coverage at \(A_J\)\\base case};
\node[proof,text width=2.8cm] (step) at (5.65,-2.02)
  {\(A_{i+1}\) implies \(A_i\)\\\(i=J-1,\ldots,0\)};
\node[proof,text width=2.8cm] (goal) at (10.65,-2.02)
  {Coverage at \(A_0\)};
\draw[->] (base.east) -- (step.west);
\draw[->] (step.east) -- (goal.west);
\end{tikzpicture}
\caption{Sampling order and proof order have separate rows. The top row
suppresses individual transitions and shows the common terminal time.
The bottom row proves coverage of the terminal law from every exact
start at each checkpoint. In the step from \(A_{i+1}\) to \(A_i\), fix
the exact start at \(A_i\), run forward to \(A_{i+1}\), then sample
independent continuations conditional on that exact next time.
The induction reverses the checkpoint index; all sampled times move
forward along the fixed walk.}
\label{fig:schedule}
\end{figure}

\subsection{Coverage from every exact checkpoint}\label{sec:checkpoints}
\label{sec:coverage}

We now apply the earlier transfer theorem to the estimates just proved.
The coordinate groups are \(\mathcal O_K/(\pi)\), their maps are reduction
modulo the two factors over each prime of \(\mathcal B_T\), and the
abstract average \(\overline L\) is exactly \(L_*\).
Averages over signed primes assign equal weight to all \(2k_T\)
prime-factor pairs.

Recall that \((\tau,\beta)\) coverage means that a law on an alphabet
of size \(p\) assigns mass at least \(\tau/p\) outside fewer than
\(p^{1-\beta}\) residues. We use the following floors and exceptional
fractions at the checkpoints already constructed:
\begin{align}
 \tau_0&=\tfrac14,& \delta_i&=2^{-i-6},&
 \tau_{i+1}&=\tau_i+4\delta_i,
 \label{eq:coverage-parameters}\\
 \eta_0&=\tfrac1{100},&&&
 \eta_{i+1}&=\eta_i\delta_i/100.\label{eq:native-eta}
\end{align}
Here \(\beta_i\), \(r_i\), and \(J\) are those of
\eqref{eq:checkpoint-parameters}--\eqref{eq:checkpoint-ranges}.
In particular,
\[
 \tau_i=\frac38-2^{-i-3}<\frac38,\qquad
 \eta_i=100^{-(i+1)}2^{-i(i-1)/2-6i}.
\]
Since \(J=O(M)\), these formulas imply, uniformly over \(0\le i\le J\),
\begin{equation}\label{eq:coverage-parameter-bounds}
 \log(1/\delta_i)=O(M),\qquad
 \eta_i\ge\exp(-O(M^2)),
 \qquad \eta_i\delta_i\beta_{i+1}\ge\exp(-O(M^2)).
\end{equation}
The last estimate is needed only for \(i<J\).

For a specified exact start \(a\) at checkpoint \(A_i\), denote the
terminal residue law of its continuation experiment by
\[
 b_{i,a,\pi}(u)=
 \Pr\{z_{t_*}\bmod\pi=u:
       \text{the remaining schedule is started at }A_i=a\}.
\]
The colon specifies the experiment, including at starts that have
probability zero under the schedule begun at time \(0\).

\begin{proposition}[Terminal residue coverage]\label{prop:coverage}
For all sufficiently large \(M\), uniformly over the batches,
\(0\le i\le J\), and all exact start times \(a\ge0\) at \(A_i\),
all but a fraction at most \(\eta_i\) of the signed primes satisfy
\begin{equation}\label{eq:coverage}
 \#\{u\in\mathcal O_K/(\pi):b_{i,a,\pi}(u)<\tau_i/p\}
 <p^{1-\beta_i}.
\end{equation}
\end{proposition}

\begin{proof}
We begin at \(A_J\) using the particularly accurate marginal estimate,
then verify every numerical hypothesis of Theorem~\ref{thm:transfer}
for the passage from \(A_{i+1}\) to \(A_i\).

\paragraph{The terminal base.}
Fix any exact start at \(A_J\).
By \eqref{eq:terminal-entropy}, the average relative entropy of the
terminal residue laws from their respective uniform laws is at most
\(e^{-90M^{20}}L_*\).
If a signed prime fails \eqref{eq:coverage}, its low-probability set
has at least \(p^{1-\beta_J}\) elements. The uniform law assigns that
set at least \((1-\tau_J)p^{-\beta_J}\) more mass than its terminal law.
Thus the total variation distance is at least
\[
 (1-\tau_J)p^{-\beta_J}
 \ge c e^{-M^{20}},
\]
using \(p\le2T\), \(\tau_J<3/8\), and
\(\beta_J\log T\le M^{20}\).
Pinsker's inequality in natural logarithms
\cite[Lemma 11.6.1]{CoverThomas} makes each such entropy deficit at least
\(c'e^{-2M^{20}}\).
Averaging the lower bound over the failing signed primes bounds their
fraction by
\[
 C L_*e^{-88M^{20}}
 =\exp(-88M^{20}+O(M))<\eta_J
\]
for all sufficiently large \(M\). This proves the base at every exact
start. The terminal marginal deficit has the accuracy needed to absorb
the power-saving exceptional-set threshold.

\paragraph{The shared data and its cost.}
Suppose coverage has been proved at \(i+1\), and fix an arbitrary
exact start \(A_i=a\). Run the schedule to the next checkpoint and put
\(A=A_{i+1}\) and \(Y=z_A\). Conditional on this exact time \(A\),
repeat the remaining continuation independently
\[
 n_i=\left\lceil T^{6\beta_i/5}\right\rceil
\]
times. Write \(h_1,\ldots,h_{n_i}\) for their physical displacements
from \(Y\), and \(\mathcal H=(h_1,\ldots,h_{n_i})\).
Every \(Y+h_\ell\) has the terminal law from the fixed start \(A_i=a\).
This one data vector is constructed before any auxiliary signed
coordinate subset is selected.

By \eqref{eq:native-data}, every \(h_\ell\) belongs to the same finite
set \(\mathcal D_{i+1}\), even as \(A\) varies. Hence its
\emph{unconditional} entropy in this fixed-start experiment satisfies
\[
 H(\mathcal H)\le n_i\log|\mathcal D_{i+1}|
 \le C_{K,D}n_i T^{r_{i+1}}.
\]
This is not an assertion of independence before conditioning on \(A\).
Combining the support bound with \eqref{eq:checkpoint-entropy} yields
\begin{equation}\label{eq:coverage-data-cost}
 \kappa_i:=\frac{H(\mathcal H)}{s_iL_*}
 \le C_{K,D}\exp\left(-\frac45\beta_i\log T+O_{K,D}(M^6)\right)
 \le e^{-M^3}.
\end{equation}
Indeed \(n_i\le2T^{6\beta_i/5}\),
\(r_i-r_{i+1}=2\beta_i\), and
\(\beta_i\log T>M^{20}\) for \(i<J\).
The exponent \(4\beta_i/5\) is the margin left after paying for all
\(n_i\) continuations. By Lemma~\ref{lem:conditioning}, the joint
entropy bound and this common cost imply
\begin{equation}\label{eq:coverage-conditional-deficit}
 \E_{p,\pi}\bigl[\log p-H(Y\bmod\pi\mid\mathcal H)\bigr]
 \le \bigl(e^{-cM^3}+\kappa_i\bigr)L_*.
\end{equation}

\paragraph{Checking the transfer inequalities.}
In Theorem~\ref{thm:transfer} take
\[
 (\tau,\delta,\tau',\beta,\beta',\eta,\eta')
 =(\tau_i,\delta_i,\tau_{i+1},\beta_i,\beta_{i+1},
   \eta_i,\eta_{i+1}).
\]
The induction hypothesis supplies the conditional coverage at every
exact value of \(A\). Equation~\eqref{eq:checkpoint-entropy} supplies
its joint entropy input with \(\epsilon_i=e^{-cM^3}\).
The parameter estimates give
\[
 \epsilon_i+\kappa_i
 \le \eta_i\delta_i\beta_{i+1}/16,
 \qquad \eta_{i+1}=\eta_i\delta_i/100,
\]
for sufficiently large \(M\), which are the two entropy budget
requirements. For its concentration requirement, \(p\le2T\) gives
\[
 n_i p^{-\beta_i}
 \ge2^{-\beta_i}T^{\beta_i/5}
 \ge\frac12\exp(M^{20}/5).
\]
It follows that
\(\delta_i^2n_i p^{-\beta_i}/2\ge
\exp(M^{20}/5-O(M))\).
This quantity dominates both
\(\log p\le1.05\,100^M+\log2\) and
\(\log(100/\delta_i)=O(M)\). Consequently
\[
 p\exp(-\delta_i^2n_i p^{-\beta_i}/2)\le\delta_i/100.
\]
The two remaining inequalities are
\[
 \delta_i^{-1}<p^{\beta_{i+1}/2},\qquad
 \log(2e/\delta_i)\le(\beta_{i+1}/4)\log T.
\]
They follow from \(\log(1/\delta_i)=O(M)\) and
\(\beta_{i+1}\log T>M^{20}/2\).
All hypotheses of Theorem~\ref{thm:transfer} now hold. It proves
coverage at \(A_i=a\), and this start was arbitrary. Downward induction
establishes the proposition uniformly over the whole schedule.
\end{proof}

At \(A_0\), the conclusion gives mass at least \(1/(4p)\) outside
fewer than \(p^{199/200}\) residues for at least \(99\%\) of the signed
primes, from every exact start. The next section will use this coverage
and the common terminal-time law to test candidate starting residues
under zero avoidance. There the repeated tests will be independent
conditional on residue vectors, whose laws mix exact starts; that
conditioning will be treated separately.

\section{Zero avoidance costs information}
\label{sec:information}

The argument follows~\cite[Proposition 7.1]{GaussianSource}. Its arithmetic
input is short-word separation modulo a factor of norm $p$, which follows
here from $\sqrt p\le |v|$ for a nonzero divisible difference $v$.

The sampling and coverage results hold for every self-avoiding walk with
step bound \(D\). We now assume that the walk lies in
\(\mathcal A(\mathcal P_M)\), where \(\mathcal P_M\) is the union of
the prime batches in \eqref{eq:batches}. Thus it avoids zero modulo
both factors of every selected rational prime. This restriction forces
short words of increments to reveal information about the starting
residues. The purpose of this section is to quantify that information
at the common terminal time \(t_*\).

For each batch \(T\), choose independently a uniform subset of
\(q_T\) rational primes, with independent fair signs. Denote all
these auxiliary choices by \(\mathcal C\). They are independent of
the walk-sampling experiment. Entropies below are always computed with
\(\mathcal C\) fixed; an expectation \(\E_{\mathcal C}\) averages
the resulting entropies and does not include the choices as part of
the random data.

For a nonnegative integer time \(t\), write
\[
 W_L(t)=(z_{t+1}-z_t,\ldots,z_{t+L}-z_{t+L-1})
\]
for the next \(L\) increments. Each letter has at most \(K_D\)
possible values. Use the dyadic lengths
\[
 L_T=2^{\lfloor\log_2(T^{2/5})\rfloor},
 \qquad \tfrac12T^{2/5}<L_T\le T^{2/5}.
\]
These lengths are short enough that a word cannot hit one residue twice
modulo a factor of norm \(p\in[T,2T]\), yet long enough that the
displacement from \(A_0(T)\) has negligible entropy compared with the
information in the word. Their dyadic form will let us partition longer
words into shorter ones in Section~\ref{sec:budget}.

Let \(X'_T\) be the selected residue vector of batch \(T\) at
\(z_{t_*}\), and let \(O'_T\) contain the selected residues of all
smaller batches at that same point.

\begin{proposition}[Information cost of one batch]
\label{prop:information-rate}
There is a constant \(c_1>0\), depending only on the fixed schedule
parameters, such that for all sufficiently large \(M\) and every
batch in \eqref{eq:batches},
\begin{equation}
 \frac{1}{L_T}\,
 \E_{\mathcal C}
 I\bigl(X'_T;W_{L_T}(t_*)\mid O'_T\bigr)
 \ge \frac{c_1}{\log T}.
 \label{eq:information-rate}
\end{equation}
The threshold for \(M\) is uniform over all infinite self-avoiding
\(D\)-step walks in \(\mathcal A(\mathcal P_M)\).
\end{proposition}

\begin{proof}
Fix a batch, and abbreviate \(L=L_T\), \(q=q_T\), and
\(A_0=A_0(T)\). Let \(X\) be this batch's selected residue vector
at \(z_{A_0}\), and let \(O\) contain the selected residues of all
smaller batches at \(z_{A_0}\). Their counterparts at \(z_{t_*}\)
are \(X',O'\). Put
\[
 s=z_{t_*}-z_{A_0},\qquad W=W_L(t_*).
\]
We will first show that repeated observations of \((s,W)\) reveal a
fixed fraction of the entropy of \(X\) left after \(O\) is known.
Then we will charge the displacement entropy separately and move the
result to \((X',O',W)\).

By \eqref{eq:global-entropy} and \eqref{eq:smaller-alphabet},
\begin{equation}
 \E_{\mathcal C}H(X\mid O)\ge(1-2e_0)qL_*.
 \label{eq:initial-conditional-entropy}
\end{equation}
Indeed, \(H(X\mid O)\ge H(X)-H(O)\), and the logarithm of the
alphabet size of \(O\) is at most
\(e_0c_0T\le e_0qL_*\). The displacement estimate
\eqref{eq:checkpoint-displacement} gives
\begin{equation}
 H(s)=O_{K,D}(T^{r_0})=O_{K,D}(T^{1/4}).
 \label{eq:package-shift-entropy}
\end{equation}
Here \(s\) has the original schedule law, which is independent of
\(\mathcal C\).

\paragraph{Testing possible checkpoint residues.}
Choose a sufficiently large fixed constant \(K_0\), specified below,
and set
\[
 m_T=\left\lceil K_0(T/L)\log T\right\rceil.
\]
For fixed \(\mathcal C\), first draw \((O,X)\) with its original
law. Conditional on those values, draw \(m_T\) independent copies
\(P_a=(s_a,W^{(a)})\) of \((s,W)\); write
\(P=(P_1,\ldots,P_{m_T})\). A conditional law at a value of
\((O,X)\) of probability zero may be chosen arbitrarily, since it
does not affect this experiment. Each one-package marginal, together
with \((O,X)\), is the original schedule law.

For a selected factor \(\pi\) of norm \(p\), a candidate
\(x\in\mathcal O_K/(\pi)\) passes package \(a\) if
\[
 x+s_a+\sum_{h=0}^{l-1}W^{(a)}_h\not\equiv0\pmod\pi
 \qquad(0\le l<L),
\]
where words are indexed from zero and the empty sum is zero.
Let \(\mathcal L_\pi(P)\) be the candidates that pass every
package. The true coordinate \(X_\pi\) always belongs to this
list: the package's exact start has the prescribed residue \(X_\pi\),
and its subsequent positions lie on the zero-avoiding walk. Thus,
almost surely, these lists are nonempty, and
\begin{equation}
 H(X\mid O,P)
 \le \E\sum_{\pi\text{ selected}}\log|\mathcal L_\pi(P)|.
 \label{eq:passing-list-entropy}
\end{equation}
For each realized \((O,P)\), the conditional support of \(X\) is
contained in the Cartesian product of these lists. No independence
between the coordinates of \(X\) is needed.

\paragraph{Coverage after conditioning on residue data.}
The packages just constructed are independent given \((O,X)\),
whereas the continuations used in Proposition~\ref{prop:coverage}
were sampled from an exact checkpoint time. To connect these two
experiments, fix \(\mathcal C\) and a value of \((O,X)\) of
positive probability. Its conditional package law is a mixture over
the posterior exact times \(a\) at \(A_0\). At each such exact
time the future law is the original continuation law: \((O,X)\)
is determined by the time and hence imposes no further condition on
the fresh continuation randomness.
More explicitly, if $K_a$ is the fresh continuation law of $(s,W)$
from the exact time $a$, then for every set $E$ of packages,
\begin{equation}\label{eq:posterior-kernel}
 \Pr\{(s,W)\in E\mid O,X,\mathcal C\}
 =\sum_a\Pr\{A_0=a\mid O,X,\mathcal C\}\,K_a(E).
\end{equation}
The kernel $K_a$ does not depend on the auxiliary prime choices.

Call a selected factor \(\pi\) \emph{favorable} for these residue
data if the posterior probability that \eqref{eq:coverage} holds at
the exact \(A_0\) start is at least \(1/2\). Let \(\chi(a,\pi)\)
indicate failure of coverage for \(\pi\) at the exact start \(a\).
An unfavorable coordinate has posterior bad probability greater than
\(1/2\), so its indicator is at most twice that probability. The
tower property gives
\begin{align}
 \E_{\mathcal C}\E_{O,X}
 \#\{\text{unfavorable selected coordinates}\}
 &\le 2\E_{\mathcal C}\E_{O,X}
       \sum_{\pi\text{ selected}}
       \E[\chi(A_0,\pi)\mid O,X,\mathcal C] \notag\\
 &=2\E_{A_0}\E_{\mathcal C}
       \sum_{\pi\text{ selected}}\chi(A_0,\pi)
 \le 2\eta_0q.
 \label{eq:unfavorable-fraction}
\end{align}
The prior law of \(A_0\) is independent of \(\mathcal C\); its
posterior law need not be. At each exact time,
Proposition~\ref{prop:coverage} bounds the fraction of bad signed
primes by \(\eta_0\), and a uniform signed subset of size \(q\)
therefore contains at most \(\eta_0q\) bad coordinates on average.
This proves the last inequality.

Fix a favorable coordinate and let \(\mu\) be the posterior law
of its exact start. Write \(G\) for the starts where coverage
holds, so \(\mu(G)\ge1/2\). At every \(a\in G\), translating
the terminal residue law by \(z_a\bmod\pi\) gives
\[
 \Pr\{s\equiv-x\pmod\pi\mid A_0=a\}\ge\tau_0/p
\]
for all but fewer than \(p^{1-\beta_0}\) candidates \(x\). Define
\[
 u_x=\mu\left\{a\in G:
     \Pr\{s\equiv-x\pmod\pi\mid A_0=a\}\ge\tau_0/p\right\}.
\]
Averaging the exceptional-set sizes yields
\[
 \sum_{x\in\mathcal O_K/(\pi)}(\mu(G)-u_x)<p^{1-\beta_0}.
\]
If \(u_x<1/4\), the summand exceeds \(1/4\). Consequently all
but at most \(4p^{1-\beta_0}\) candidates satisfy \(u_x\ge1/4\).
We next show that each of these candidates is unlikely to survive
all the packages.

\paragraph{A short word supplies disjoint chances of rejection.}
For a candidate with \(u_x\ge1/4\), take an exact start counted
by \(u_x\). The smoothing estimate \eqref{eq:smoothing}, applied
at that start, shows for every \(0\le l<L\) that
\[
 \Pr\{z_{t_*+l}-z_{A_0}\equiv-x\pmod\pi\mid A_0=a\}
 \ge\tau_0/(2p).
\]
Indeed \(l\le T_+\), and \(T_+^{-9}\le\tau_0/(2p)\) for all
batches once \(M\) is sufficiently large. Mixing over the posterior
starts gives hit probability at least \(\tau_0/(8p)\) at each
offset.

For a single package, these \(L\) hit events are disjoint. If two
offsets hit, the two walk positions have equal residues modulo
\(\pi\). Their difference is nonzero by self-avoidance, and hence
has length at least \(\sqrt p\). Its length is also at most
\(DL<\sqrt p\), since \(L\le T^{2/5}\) and \(p\ge T\).
This contradiction establishes disjointness. One conditional package
therefore rejects the candidate with probability at least
\(cL/p\), where \(c=\tau_0/8\).

Independence of the packages given \((O,X)\) now yields, for every
favorable coordinate,
\begin{equation}
 \E[|\mathcal L_\pi(P)|\mid O,X]
 \le4p^{1-\beta_0}+p\exp(-cLm_T/p)
 \le5p^{1-\beta_0}.
 \label{eq:passing-list-size}
\end{equation}
Choose the fixed \(K_0\) large enough for the second inequality;
this is possible because \(T\le p\le2T\) and
\(Lm_T/p\ge(K_0/2)\log T\). The choices and the lower threshold
for \(M\) are uniform in the residue data and the walk.

By Jensen's inequality, the expected logarithm of a favorable list's
size is at most \((1-\beta_0)\log p+\log5\). For an unfavorable
coordinate use \(\log p\). Equations
\eqref{eq:passing-list-entropy}--\eqref{eq:passing-list-size} imply
\[
 \begin{aligned}
 \E_{\mathcal C}H(X\mid O,P)
 &\le(1-\beta_0)qL_*
       +2\eta_0\beta_0q\log(2T)+q\log5\\
 &\le(1-\beta_0/2)qL_*
 \end{aligned}
\]
for large \(M\). Here \(\eta_0=1/100\),
\(L_*\ge\log T\), and \(\log5/L_*\to0\).
Subtracting this bound from \eqref{eq:initial-conditional-entropy}
and using \(e_0=\beta_0/50\), we obtain
\begin{equation}
 \E_{\mathcal C}I(X;P\mid O)\ge(\beta_0/3)qL_*.
 \label{eq:package-information-lower}
\end{equation}
Repeated tests have thus exposed a fixed fraction of the checkpoint
residue entropy. It remains to place the cost in the terminal word
itself, since only terminal words will enter the common budget.

\paragraph{Transporting the information to the terminal time.}
For fixed \(\mathcal C\), conditional independence gives
\[
 \begin{aligned}
 I(X;P\mid O)
 &=H(P\mid O)-\sum_{a=1}^{m_T}H(P_a\mid O,X)\\
 &\le\sum_{a=1}^{m_T}I(X;P_a\mid O)
 =m_TI(X;s,W\mid O).
 \end{aligned}
\]
There are two costs in removing the displacement. First,
\(I(X;s\mid O)\le H(s)\). Second, given the full algebraic-integer
displacement \(s\), residue addition is a bijection between
\((O,X)\) and \((O',X')\), so
\[
 I(X;W\mid O,s)=I(X';W\mid O',s).
\]
For any finite variables,
\[
 I(A;B\mid C,S)-I(A;B\mid C)
 =I(A;S\mid B,C)-I(A;S\mid C)\le H(S).
\]
Removing the conditioning on \(s\) therefore costs at most another
\(H(s)\). In total,
\begin{equation}
 I(X;s,W\mid O)\le I(X';W\mid O')+2H(s).
 \label{eq:translate-information}
\end{equation}
The one-package marginal is the original schedule law. Thus the
variables on the right are precisely
\(X'_T,O'_T,W_{L_T}(t_*)\), under the same terminal law as for
every other batch.

Finally, \(qL_*\ge c_0T\) and
\(m_T\le2K_0(T/L)\log T\) for large \(T\). Equations
\eqref{eq:package-information-lower},
\eqref{eq:translate-information}, and
\eqref{eq:package-shift-entropy} give
\[
 \E_{\mathcal C}I(X';W\mid O')
 \ge\frac{\beta_0c_0}{6K_0}\frac{L}{\log T}-O_{K,D}(T^{1/4}).
\]
Since \(T^{1/4}=o(L/\log T)\), this proves
\eqref{eq:information-rate} with, for example,
\(c_1=\beta_0c_0/(12K_0)\).
\end{proof}

\section{The common-law entropy budget}
\label{sec:budget}

We conclude with the entropy telescope of
\cite[Lemma 8.1 and Section 8]{GaussianSource}.

Each batch now charges a positive amount of information to an increment
word. We must show that these charges can be added, despite the different
word lengths. The residue vectors will be nested in increasing batch
order. Knowing the earlier increments updates the residue vector to the
start of each new block, while the smoothing of \(t_*\) compares that
block's law with the law at \(t_*\). These two facts make the entropy
differences telescope.

\begin{lemma}[A common-law entropy telescope]
\label{lem:telescope}
For every fixed collection \(\mathcal C\) of prime choices,
\begin{equation}
 \sum_T\frac{I(X'_T;W_{L_T}(t_*)\mid O'_T)}{L_T}
 \le\log K_D+o(1),
 \label{eq:information-telescope}
\end{equation}
where the error tends to zero uniformly over the choices and the walks
as \(M\to\infty\).
\end{lemma}

\begin{proof}
Order the batches as \(T_1<\cdots<T_{n_B}\), and put
\(L_j=L_{T_j}\). For every time \(t\), let \(Q_j(t)\) contain
all selected residues from batches through \(T_j\) at \(z_t\);
let \(Q_0\) be empty. Define
\[
 a_j=\frac{H(W_{L_j}(t_*)\mid Q_{j-1}(t_*))}{L_j},
 \qquad
 b_j=\frac{H(W_{L_j}(t_*)\mid Q_j(t_*))}{L_j}.
\]
The \(j\)-th charge is \(a_j-b_j\). We claim that the initial
entropy rate for batch \(j+1\) is bounded, up to a small error,
by the remaining rate \(b_j\) after batch \(j\).

Both lengths are powers of two and \(L_j\le L_{j+1}\), so
\(L_j\) divides \(L_{j+1}\). Partition the longer word into
blocks of length \(L_j\). For a block starting at offset \(a\),
\(Q_j(t_*)\) and the preceding increments determine
\(Q_j(t_*+a)\), by adding their sum in every residue coordinate.
The entropy chain rule, followed by removal of conditioning, gives
\[
 H(W_{L_{j+1}}(t_*)\mid Q_j(t_*))
 \le\sum_{\substack{0\le a<L_{j+1}\\L_j\mid a}}
 H(W_{L_j}(t_*+a)\mid Q_j(t_*+a)).
\]

Both the block and its starting residue vector are deterministic
functions of the starting time on the fixed walk. By
\eqref{eq:smoothing}, their joint law at \(t_*+a\) differs from
that at \(t_*\) in total variation by at most \(T_+^{-9}\), since
\(a<L_{j+1}\le T_+^{2/5}\le T_+\). This is approximate invariance
of the sampled time law; no stationarity of the walk is assumed.

The logarithm of the full residue alphabet is at most
\[
 \sum_T k_T\log(2T)=O(T_+),
\]
by \eqref{eq:prime-count} and geometric spacing of the batches.
The block alphabet contributes at most
\(L_j\log K_D=O_{K,D}(T_+)\). Lemma~\ref{lem:continuity} therefore
gives, uniformly in the block and in \(\mathcal C\),
\[
 \begin{aligned}
 H(W_{L_j}(t_*+a)\mid Q_j(t_*+a))
 &\le H(W_{L_j}(t_*)\mid Q_j(t_*))+\epsilon_M,\\
 \epsilon_M&=O_{K,D}(T_+^{-7}).
 \end{aligned}
\]
Indeed the continuity bound is
\(2h(T_+^{-9})+O_{K,D}(T_+^{-8})\), which is smaller than the displayed
error for sufficiently large \(M\). Dividing the block sum by
\(L_{j+1}\) now yields
\[
 a_{j+1}\le b_j+\epsilon_M/L_j\le b_j+\epsilon_M.
\]
There are \(n_B=O(\log T_+)\) batches, so
\[
 \sum_{j=1}^{n_B}(a_j-b_j)
 \le a_1-b_{n_B}+(n_B-1)\epsilon_M
 \le\log K_D+o(1).
\]
Here \(b_{n_B}\ge0\), and the \(K_D\)-letter increment alphabet
gives \(a_1\le\log K_D\).
\end{proof}

This telescope is methodologically related to Tao's entropy-decrement
argument~\cite[Section~3, Equation~(40) and Lemma~17]{TaoEntropyDecrement}:
approximate translation invariance and conditional block subadditivity
limit accumulated information. Here the information charges arise from
zero avoidance across nested prime batches, and the preceding proof
establishes the required bound for our single terminal-time law.

\begin{proof}[Proof of Theorem~\ref{thm:sieve}]
Fix \(K,D\) and all schedule constants. Suppose that, for a given
sufficiently large \(M\), an infinite self-avoiding \(D\)-step walk
lies in \(\mathcal A(\mathcal P_M)\). Averaging
Lemma~\ref{lem:telescope} over \(\mathcal C\) and applying
Proposition~\ref{prop:information-rate} gives
\begin{equation}
 c_1\sum_T\frac1{\log T}\le\log K_D+o(1).
 \label{eq:final-information-bound}
\end{equation}

For each \(\lceil M/2\rceil\le m\le M\), the interval
\([X_m,1.05X_m]\) contains at least \(cX_m/\log B\) of the
numbers \(\log T=j\log B\), for an absolute \(c>0\) and all
sufficiently large \(M\). Its contribution to the sum in
\eqref{eq:final-information-bound} is at least
\(c/(1.05\log B)\). There are order \(M\) such disjoint
intervals. Their total contribution tends to infinity, whereas
\(c_1\), \(B\), and \(K_D\) are fixed. This contradicts
\eqref{eq:final-information-bound} once \(M\) is sufficiently large.

Every estimate and every lower threshold for \(M\) is uniform over
the hypothetical avoiding walks. Choose one such \(M\), depending
only on \(K,D\), and set \(\mathcal P_D=\mathcal P_M\). This is
one finite set of rational primes, with both factors imposed in
\(\mathcal A(\mathcal P_D)\), for which no infinite avoiding walk
exists. The auxiliary signed subsets were used only to average the
information inequalities; they do not make the final sieve depend on
the walk. This proves Theorem~\ref{thm:sieve} and supplies the input
to the periodicity argument in Section~\ref{sec:consequences}.
\end{proof}

\appendix
\section{Methods and sources for the quadratic extension}
\label{sec:changes}
The proof above uses the same sequence of analytic estimates as the
Gaussian source. The following table identifies the steps that require arithmetic
information about $K$.
\begin{center}\small
\begin{tabular}{p{0.27\textwidth}p{0.63\textwidth}}
\toprule
Source ingredient & Quadratic replacement\\
\midrule
Gaussian lattice & Normalized full Minkowski lattice, minimum spacing
at least one; covolume $\sqrt{|\Delta_K|}/2$.\\
$p\equiv1\pmod4$ & Principal split primes of density $1/(2h_K)$.\\
Norm identity & $0<N(v)\le|v|^2$ for nonzero $v$, sufficient in every
used direction.\\
Integral determinant & Physical determinants lie in $c_K\mathbb Z$;
common factors multiply their divisibility by $N(\gamma)$.\\
Primitive direction & Primitive in any integral basis; the intersection
of the conjugate ideals is $(p)$.\\
Finite associates & Finitely many close pairs at finitely many signed
norms, followed by Lemma~\ref{lem:restore}.\\
Coverage and information & Additive finite residue groups, planar
displacement support bounds, and the same short-word separation.\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Which steps of the Gaussian entropy proof extend?}
\label{sec:entropy-comparison}

Fix a step bound and a self-avoiding walk. The walk is deterministic;
the random variables in Sections~\ref{sec:geometry}--\ref{sec:budget}
come from times sampled along it and choices of prime factors.
The comparison below follows the order of the Gaussian manuscript
\cite[Sections~4--8]{GaussianSource}. Module names link to the
corresponding proofs at the cited revision of~\cite{QuadraticLean}.

\paragraph{Choosing the residue coordinates.}
The Gaussian proof uses the two factors of each rational prime
$p\equiv1\pmod4$. Here one needs two distinct \emph{principal}
prime ideals above $p$, each of index $p$. A fair sign selects one of
them; reduction gives an additive group of exactly $p$ possible
values. Principality will also allow the removed irreducibles to be
identified as associates of generators. Section~\ref{sec:preliminaries}
obtains batches of the requisite size from the ordinary Hilbert class
field and Chebotarev, with density $1/(2h_K)$ replacing $1/2$.
Lean builds these quotients in \qmodule{ResidueQuotient} and obtains
the weaker window estimate sufficient for its choice of batches in
\qmodule{PrincipalPrimeFamily}; see Appendix~\ref{sec:formal-supply}.

\paragraph{Counting and separating differences (Gaussian Lemmas~4.1--4.2).}
The lower bound for $|E-E|$ uses the area of a torus swept out by two
paths in the walk segment. It requires an additive plane lattice,
minimum spacing, and bounded steps. In \qmodule{PlanarGeometry}, a
choice of integral basis identifies the additive group with the Gaussian
lattice, so Lean applies the original difference-counting lemma and
rescales the estimate. Multiplication enters only when testing whether
two differences collide modulo a signed product. If $c$ divides both
witnesses, their determinant is a multiple of $c_K N(c)$ in the
normalized embedding. Once this exceeds the rectangle's determinant
bound, the witnesses must be collinear. On a primitive lattice
direction $v$, at most one prime ideal above each $p$ can divide $v$,
since their intersection is $(p)$. The product of the eligible primes
is at most $N(v)\le |v|^2$. These two facts supply the quadratic
inputs to the Gaussian proof of Lemma~\ref{lem:rectangle}. Lean proves
them in integral-basis coordinates and scales those coordinates to
dominate the absolute norm. The sign concentration and Boolean-cube
expansion estimates then apply directly
(\qmodule{SignedSieve}, \qmodule{SignedGeometry}).

\paragraph{Gaining entropy at an endpoint (Gaussian Lemma~4.3).}
Sampling uniformly from the \emph{distinct} differences, choosing one
representative pair per difference, and taking a fair endpoint gives
exactly the Gaussian transition. When reduction separates the
differences, their residues retain the entropy of that uniform sample.
The chain rule applied to a random ordering of the factors bounds the
entropy in a fresh coordinate after the earlier endpoint coordinates
are known. The only further geometric cost is the entropy of a
displacement of radius $R$, at most $\log |\Lambda\cap B(0,R)|$.
Planar lattice counting bounds this by $2\log R+O_K(1)$ for $R\ge1$.
Thus the normalized entropy deficit is again at most half the previous
deficit plus the scale error in~\eqref{eq:enrichment}. Lean proves the
fresh-coordinate and fair-endpoint estimates for the quadratic
residues in \qmodule{FreshEntropy} and \qmodule{PointEnrichment};
\qmodule{TimeLaw} applies them to the next sampled time.

\paragraph{Turning joint entropy into coverage (Gaussian Sections~5--6).}
At an exact checkpoint, sample several independent continuations.
Their displacements form one random vector shared by every residue
coordinate. Revealing that vector costs its entropy once. If too
many coordinates gave little probability to too many residues, the
displacements would put the starting residues on short lists, in
conflict with the joint entropy estimate. The shared-conditioning,
list, and concentration arguments carry over for finite additive groups.
The field enters through the group sizes and the bound on the
displacement alphabet. Lean's \qmodule{EntropyBand} uses the Gaussian
finite-law theorem \texttt{lowResidues\_backward} with these quadratic
inputs. Both manuscripts iterate the transfer through the checkpoints
of a three-band schedule. Both Lean developments obtain a sufficiently
accurate base estimate and use one backward transfer per selected
batch. The parallel constructions in Gaussian \gmodule{BatchParameters}
and quadratic \qmodule{BatchParameters} make this distinction explicit.

\paragraph{Charging a prime batch for zero avoidance (Gaussian Proposition~7.1).}
This is the first stage that assumes the walk avoids the sieve.
Two positions in a short word cannot have the same residue modulo a
factor of norm $p$: their difference $v$ would be nonzero by
self-avoidance, and $p\le N(v)\le |v|^2\le (DL)^2<p$.
The middle inequality replaces the Gaussian identity $N(v)=|v|^2$.
The disjoint hits give distinct tests of a proposed starting residue.
Coverage bounds the expected size of the surviving list, allowing for
the exceptional low-probability residues; the true candidate always
survives. Repeated continuations are sampled conditionally on the old
and current residue data, and the coverage estimate from exact starting
times is averaged over the corresponding conditional distribution of
starts. The resulting list bound gives the Gaussian lower bound $c_{K,D}/\log T$ per increment
on average over choices in a batch near $T$. In Lean,
\qmodule{WalkWords} proves disjointness from the quadratic norm bound.
\qmodule{WalkPackage} transports the estimate from a displacement
and a word to the word at the common terminal time. For the preceding
list estimate it applies the original finite-law result \texttt{posterior\_passing\_information\_lower}.
The latter theorem is stated in Gaussian \gmodule{PassingInformation}
and applies directly to the quadratic residue types.

\paragraph{Adding the charges (Gaussian Lemma~8.1).}
Given the old residues, a prefix of a word determines the residues at
the start of its next block by addition. Divisibility of the block
lengths permits subdivision; smoothing compares the shifted blocks
at a common time law. The chain rule then gives
\eqref{eq:information-telescope}. Beyond these additive operations,
the upper bound needs only the cardinality of the increment alphabet
and a bound on the finite residue alphabets for the smoothing error.
Lean supplies these bounds in plane coordinates and proves the
comparison of entropy rates in \qmodule{InformationTelescope}.
Both manuscripts average the telescope over independently chosen
signed subsets. Both Lean proofs first use a batch average to find
an extension of the already chosen factors with sufficient conditional
information, then telescope along the resulting nested sequence
(Gaussian \gmodule{BatchCertificate}, quadratic \qmodule{BatchCertificate}).
The dense bins and window parameters that make the sum exceed the
budget are compared in Appendix~\ref{sec:formal-schedule}.

\paragraph{Returning to irreducibles.}
The entropy contradiction gives a finite periodic sieve. Periodicity
bounds its surviving components, as in the Gaussian proof. In a real
quadratic field even one removed prime element has infinitely many
associates. Lemmas~\ref{lem:close-pairs} and~\ref{lem:restore} supply
the separate quadratic argument for putting them back. This last use
of trace and norm occurs after the entropy estimates are complete.

The theorem is about irreducibles, so it also applies to the subset of
prime elements in a non-UFD. All associates of irreducibles are included;
units themselves are not vertices. No fundamental-domain restriction is imposed on the
vertices. The bound is uniform in the starting vertex, but is not
claimed uniform in $K$ or computationally practical.

For the real quadratic metric, $\Phi$ is an additive lattice embedding,
not a ring homomorphism into $\mathbb C$. Ambient rotations used in the
geometric argument are separate from ring multiplication. No step of
the proof asserts that multiplication by an algebraic integer is a
Euclidean similarity.

The norm estimate is therefore one necessary interface of this proof,
but it is not its only arithmetic input. We also use complementary
principal factors, finite residue fields, determinant divisibility,
a sufficiently abundant supply of suitable primes, and quadratic
trace--norm rigidity for exceptional close pairs. These properties hold
for every quadratic field. The argument does not assert that they are
necessary for a moat theorem in other settings, or establish a theorem
in higher degree.

\subsection{Entropy decrement, discrepancy, and the Gaussian moat}
\label{sec:entropy-history}

Shannon studied the information per symbol in a block of successive
observations~\cite[Part~I, Sections~6--7]{Shannon}. For a stationary
process on a finite alphabet, the chain rule and stationarity give
$H_{m+n}\le H_m+H_n$, where $H_m$ is the entropy of a block of length
$m$. Thus $H_m/m$ has a limit. In the entropy theory of Kolmogorov and
Sinai one obtains such a process by recording which cell of a finite
partition an orbit visits at each time~\cite{Kolmogorov,Sinai}.
Tao describes his decrement as a quantitative form of this subadditivity
argument. He also draws analogies with density and energy increments
in proofs of Szemer\'edi's theorem and with the entropy-compression
argument of Moser and Tardos~\cite[Introduction]{TaoEntropyDecrement};
see also~\cite{TaoSzemeredi,MoserTardos}.

\paragraph{The scale selected by Tao.}
In the Liouville-function case, Tao samples an integer $n$ with
logarithmic weight and observes the word
$X_H=(\lambda(n+1),\ldots,\lambda(n+H))$. Here $\lambda(n)=(-1)^{\Omega(n)}$,
with prime factors counted with multiplicity. The residue data $Y_H$
record $n$ modulo the product of a chosen range of primes, and hence
determine which of them divide each $n+j$. The reduction in uncertainty
about the word on learning these data is its mutual information
$I(X_H;Y_H)$. For an admissible multiple $kH$, Tao obtains
\[
 \frac{H(X_{kH})}{kH}
 \le \frac{H(X_H)}{H}-\frac{I(X_H;Y_H)}{H}+O(1/k).
\]
Indeed, $Y_H$ determines the corresponding residue data at every
known shift. Its entropy cost can therefore be spread over $k$ blocks;
approximate translation invariance lets one compare their laws.
A large mutual information at every candidate scale would force the
nonnegative entropy per symbol to decrease too far. At the scale
selected by this argument, the dependence is weak enough to apply
concentration to the arithmetic correlation sum
\cite[Section~3, Eq.~(40) and Lemma~17]{TaoEntropyDecrement}.

The connection to discrepancy passes through the resulting two-point
correlation theorem for multiplicative functions. A Fourier reduction
from Polymath5 converts a putative bounded-discrepancy sign sequence
into a random completely multiplicative function with uniformly bounded
mean-square partial sums. Tao uses the logarithmically averaged Elliott
theorem to show that such a function must, with high probability,
approximate a modulated Dirichlet character on primes over a long
range. An extension of a second Polymath5 argument rules out that
remaining case. This proves that for every sign sequence $f$ the sums
$\sum_{j=1}^m f(jd)$ are unbounded in absolute value as $m,d$ vary
\cite[Sections~1 and~3--4]{TaoDiscrepancy}.

\paragraph{The information forced by a walk.}
In the Gaussian argument the word consists of successive increments
of a fixed walk, sampled at a random time. If its partial sums are
$s_1,\ldots,s_L$, then avoidance of zero modulo $\pi$ rules out
$-s_1,\ldots,-s_L$ as starting residues. To turn this observation into
an entropy bound one must show that the excluded residues carry enough
probability, even after earlier prime batches have been revealed.
The Gaussian proof obtains the needed coverage by sampling differences
of points on the path and using shared continuation data to control
many residue coordinates at once~\cite[Sections~4--6]{GaussianSource}.

For a batch of primes near $T$, these exclusions force an average
conditional mutual information of at least $c/\log T$ per increment.
All batches use the same smoothed sampling time. Splitting longer
increment words into shorter ones then makes the successive losses
telescope, with total at most $\log K_D+o(1)$ per increment because
only $K_D$ increments are available. Enough batches make the sum of
the lower bounds exceed this quantity. The comparison of entropy
across block lengths is the step traced to Tao; the geometric coverage
estimate and the lower bound forced by zero avoidance are the
contributions of the Gaussian argument~\cite[Proposition~7.1 and
Lemma~8.1]{GaussianSource}.

\section{Correspondence with the Lean formalization}
\label{sec:formalization}
The development in \path{QuadraticMoat/} of~\cite{QuadraticLean} proves the
same all-quadratic component theorem. It reuses the general probability
infrastructure of~\cite{GaussianSource} and supplies new arithmetic,
geometry, and restoration modules. The exposition above stays close to
the original manuscript; the formal proof uses a different prime-supply estimate, sampling
schedule, and selection of nested residue factors. We record these choices so that the mathematical statement
and its verification can be compared precisely.

\subsection{The statement, metric, and exceptional vertices}
The file \path{QuadraticMoat/Main.lean} contains the theorem
\begin{center}\small
\path{QuadraticMoat.irreducible_components_uniformly_bounded}.
\end{center}
It states that, for a number field
$K$ of degree two and every real $D$, there is a natural number $B$
such that every component of the graph of irreducible elements is finite
and has cardinality at most $B$. The vertices are actual elements of
$\mathcal O_K$; associates are not identified. The distance is the
Euclidean distance in the full mixed Minkowski embedding. In the real
case it is $\sqrt2$ times the normalized distance used in this paper,
as explained in Section~\ref{sec:introduction}.

For the geometric estimates, the formal proof uses suitably scaled
integral-basis coordinates and then transfers the result to the full
Minkowski metric by a fixed norm comparison. The coordinate map is
additive; no complex ring embedding or similarity property of
multiplication is assumed. This is another realization of the planar
arithmetic interfaces in Section~\ref{sec:preliminaries}.

The close-pair argument is formalized as a finiteness statement. The
restoration proof uses the slightly looser bound
\[
 \max\{M,(|F_{(M+1)D}|+1)(1+K_D M)\},
\]
with balls and distances interpreted in the formal metric. The sharper
numerical bounds in Lemmas~\ref{lem:close-pairs} and~\ref{lem:restore}
are part of the written argument, rather than exported numerical
claims of the Lean development. Both forms give the same uniform
component conclusion.

\subsection{Prime supply without a natural-density asymptotic}
\label{sec:formal-supply}
The counting asymptotic~\eqref{eq:prime-count} is a convenient classical
input for the written proof. The formal proof establishes a weaker
statement sufficient for the entropy argument: many dense,
well-separated prime batches in each sufficiently large logarithmic
window. We give its derivation here.

Put $H=H_K$ and $d=[H:\mathbb Q]=2h_K$. For a rational prime $p$, let
$b_H(p)$ count the prime ideals of $\mathcal O_H$ of absolute norm $p$.
Outside the finite set of primes dividing $\Delta_K$,
\[
 b_H(p)=d\,\mathbf1_{\{p\in\mathcal P_K^{\mathrm{pr}}\}}.
\]
Indeed, a norm-$p$ prime of $H$ contracts to a norm-$p$ prime of $K$
with relative residue degree one. Since $H/K$ is unramified and Galois,
this contracted prime splits completely in $H$, and is principal by
Hilbert class field reciprocity~\cite[Introduction, Theorem 0.4;
Chapter V, Example 3.9]{MilneCFT}. Conversely, the two principal primes
above a principal-split $p$ each have $[H:K]$ primes of norm $p$ above
them. This count uses only that $H/K$ is Galois.

For real $s>1$, the Euler product and the positive residue of the
Dedekind zeta function at $1$ give
\[
 (s-1)\zeta_H(s)\longrightarrow\kappa_H>0,
 \qquad
 \log\zeta_H(s)=\sum_{\mathfrak q}(N\mathfrak q)^{-s}+R_H(s)
 \quad(s\downarrow1);
\]
see~\cite[Chapter 7]{MarcusNumberFields}. The remainder $R_H(s)$ has a
finite limit: its summands are
$-\log(1-(N\mathfrak q)^{-s})-(N\mathfrak q)^{-s}$, bounded uniformly
for $s\ge1$ by $C(N\mathfrak q)^{-2}$. Prime ideals of absolute residue
degree at least two contribute another series with a finite limit at
$1$, since their norms are at least $p^2$ and at most $d$ prime ideals
lie above each rational prime $p$. Dominated convergence and the norm
count therefore give
\begin{equation}\label{eq:formal-prime-regularization}
 F_K(s):=\sum_{p\in\mathcal P_K^{\mathrm{pr}}}p^{-s},\qquad
 F_K(s)-\delta_K\log\frac1{s-1}\longrightarrow B_K\in\mathbb R,
 \quad \delta_K=\frac1d.
\end{equation}

Logarithmic moments follow without differentiating an error term.
For $j>0$ and $0<\varepsilon<j$, positivity gives
\begin{align*}
 \frac{F_K(1+j/X)-F_K(1+(j+\varepsilon)/X)}{\varepsilon}
 &\le \frac1X\sum_{p\in\mathcal P_K^{\mathrm{pr}}}
             \frac{\log p}{p^{1+j/X}}\\
 &\le
 \frac{F_K(1+(j-\varepsilon)/X)-F_K(1+j/X)}{\varepsilon}.
\end{align*}
These are $1-e^{-u}\le u\le e^u-1$ applied term by term. First let
$X\to\infty$ using~\eqref{eq:formal-prime-regularization}, and then
let $\varepsilon\downarrow0$. The middle expression tends to
$\delta_K/j$.

The polynomial-window argument in the Gaussian formal development
\cite{GaussianSource} converts these moments into a positive window
mass. A concrete choice is
\[
 P(y)=y^{1431}(1-y)^{2567}(y-7/20)(11/30-y).
\]
On $[0,1]$ it is at most $1$ and is nonpositive outside $[7/20,11/30]$.
The elementary beta-integral recurrence gives the explicit positivity
check
\[
 \int_0^1P(y)\,dy
 =\frac{1427}{120030000}\int_0^1y^{1431}(1-y)^{2567}\,dy>0.
\]
With $y_p=e^{-\log p/X}$, the inequalities
$e^{-1.0499}<7/20<11/30<e^{-1.001}$ show that $y_pP(y_p)$ is at most
the indicator of $e^{1.001X}\le p\le e^{1.0499X}$.
Expanding $P$ and applying the moment limits gives
\[
 \frac1X\sum_{p\in\mathcal P_K^{\mathrm{pr}}}
       \frac{\log p}{p}\,y_pP(y_p)
 \longrightarrow\delta_K\int_0^1P(y)\,dy>0.
\]
Consequently, for some $a_K>0$ and all sufficiently large $X$,
\begin{equation}\label{eq:formal-prime-window}
 \sum_{\substack{p\in\mathcal P_K^{\mathrm{pr}}\\
       e^{1.001X}\le p\le e^{1.0499X}}}\frac{\log p}{p}
 \ge a_KX.
\end{equation}
The finite limit in~\eqref{eq:formal-prime-regularization} matters:
positive Dirichlet density alone would not justify this finite-difference
argument or the resulting window bound.

Partition the primes into dyadic bins $[2^j,2^{j+1})$. Each bin has bounded mass. Indeed, with $n=2^j$, every
prime in $(n,2n]$ divides $\binom{2n}{n}\le 4^n$. Consequently
$\sum_{n<p\le 2n}(\log p)/p\le \log 4$; including the lower endpoint
in the dyadic convention changes this by at most $(\log n)/n$. The window in~\eqref{eq:formal-prime-window} meets $O(X)$ bins,
so at least $t_KX$ of them have mass bounded below by a positive constant.
Moreover,
\[
 \sum_{\substack{p\in\mathcal P_K^{\mathrm{pr}}\\2^j\le p<2^{j+1}}}
       \frac{\log p}{p}
 \le \frac{\log(2^{j+1})}{2^j}
       \#\bigl(\mathcal P_K^{\mathrm{pr}}\cap[2^j,2^{j+1})\bigr).
\]
Each retained bin therefore contains at least
$\eta_K2^j/\log(2^{j+1})$ suitable primes. For any fixed positive integer
$q$, retaining a most populous residue class of indices modulo $q$
loses at most a factor $q$ and separates successive indices by at least
$q$. Thus there are at least $tX$ dense bins with
$X\le j\log2\le1.05X$ and the required separation. Their total
reciprocal-logarithmic weight is bounded below in every window, while
the cost of preceding bins is controlled by a geometric series.
These are the supply properties needed by the formal entropy argument.

\subsection{The schedule and the final information budget}
\label{sec:formal-schedule}
The written proof uses the three bands of Section~\ref{sec:schedule}
and several backward coverage transfers. The formal proof instead fixes
a sufficiently large finite number $W$ of windows, and lets their common
size tend to infinity:
\[
 X_w=100^w e^m,\qquad 0\le w<W,\qquad m\longrightarrow\infty.
\]
In each window it selects the separated dense dyadic bins just proved
to exist. Accurate entropy estimates use a grid parameter $e^{-m^2}$
and $4m^2$ iterations. The estimates suffice for one coverage transfer
from a base exceptional-set threshold $p e^{-100}/64$ to the threshold
$p e^{-X_w/200}$. This avoids reproducing the manuscript's particular
multistage induction while keeping its entropy and shared-displacement
mechanism.

Following the Gaussian Lean development, the formal information argument
selects residue factors successively,
extending the factors already retained from earlier batches. The written
proof averages over independently chosen signed subsets instead.
In both arguments the relevant residue data are nested, the terminal
time law is common to all batches, and smoothing controls its translates.
Each window contributes a positive amount to the information lower
bound, independently of its size. Choosing $W$ sufficiently large makes
the sum exceed the entropy of the finite increment alphabet. This yields
the same finite sieve and, by periodicity and restoration, the same
all-quadratic theorem. The formal verification thus covers this
implementation of the proof, rather than each numerical choice in the
written schedule.

\subsection{Verification record and software attribution}
The development uses Lean~4~\cite{Lean4}, mathlib~\cite{Mathlib}, and the
ClassFieldTheory and AINTLIB libraries~\cite{ClassFieldTheorySoftware,AINTLIB}.
The compiler is pinned to Lean~4.34.1; dependency revisions and the
compatibility patches are recorded in the accompanying project. The
Gaussian modules from~\cite{GaussianSource} retain their original
Apache License 2.0 attribution.

The stored build log records a successful build,
and the final endpoint audit reported only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}, the standard logical
axioms used here. It reported neither \texttt{sorryAx} nor additional
mathematical axioms. In particular, the endpoint assumes no unique
factorization, finite unit group, prime-supply assertion, or finite-sieve
assertion. The only field restriction is $[K:\mathbb Q]=2$.
From the root of the configured repository, the checks are
\begin{verbatim}
./lakew build QuadraticMoat
./lakew env lean checkpoints/AuditFinal.lean
\end{verbatim}
The saved outputs are \path{logs/final-build.log} and
\path{logs/final-axioms.log}. This record concerns the formal theorem;
the explanations and correspondence above remain part of the human-readable
mathematical exposition.

\section*{Acknowledgments and attribution}
This manuscript revises the October 7, 2026 quadratic-field exposition
prepared with Codex. Substantial portions of the text and the analytic
argument are adapted from OpenAI's Gaussian moat paper~\cite{GaussianSource},
distributed under the Apache License, Version 2.0. A copy of the license
accompanies the source. The quadratic adaptation introduces the principal
split prime supply, the norm and determinant estimates for a general
quadratic lattice, and the restoration of exceptional associates.

\end{document}